\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[hmargin=1in,vmargin=0.97in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}{Example}[section]
\newcommand{\E}{\mathbb E}
\newcommand{\KL}{D_{\mathrm{KL}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\title{Time Reversal and the Memory Cost of Prediction}
\author{Zhongpai Gao}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Which takes less memory, predicting a signal forward or predicting
it backward? The answer can change when several recordings share
one device. We give a signal for which backward prediction is
cheaper at high accuracy on one recording. With many independent
recordings and a single error allowance, the same device needs
asymptotically three bits per recording forward and between
$3.9940$ and $3.9942$ backward. For an exponentially shrinking
error allowance, the extra cost of reading backward tends to a
strictly smaller positive limit as the decay rate tends to infinity.
We then ask how much memory is needed when no finite string
erases the effect of the past. For $k$ independent recordings of a positive finite hidden Markov source at fixed total log loss,
round the observable part of the hidden-state distribution to a grid
of spacing $1/\sqrt{k}$. The entropy of the rounded distribution gives the required bits
per recording up to a bounded error. A recorder that updates
after each observation attains this bound, including the memory
needed to recover when a list of forecasts no longer fits.
For two hidden states with positive invertible updates, we express
the leading cost in each direction through the uncertainty left
about the latest symbol when the current forecast is known.
\end{abstract}


\section{Introduction}

Play a recording up to a chosen moment, stop it, and ask what
will come next. Now play the same recording backward and ask the
same question. A recorder with limited memory might find one
direction easier. What happens if the recorder must follow a
hundred independent recordings at once?

There are two ways a forecast can be expensive to store. When very high precision is required, the recorder may have to
distinguish forecasts even after exceptionally long runs. Or the recorder
may face many different forecasts in everyday use. Our first
example separates these effects. One favours reading backward,
the other reading forward.

The second question is how to keep the forecasts up to date when
their number is unbounded. Theorems~\ref{thm:scale}
and~\ref{thm:ambiguity} give a way to compute the growth in memory
from a single recording. The construction pays for every possible
state, including those used after an overflow. Its error allowance
covers all recordings and the entire future.

The source law is known. Write $d_L^\to$ and $d_L^\leftarrow$ for the
least expected extra log loss on the entire future, relative to
keeping the whole past, when the recorder keeps one of $L$ states.
We allow any summary of the past, including randomized summaries.
The subscript $\mathrm{on}$ restricts the infimum to a stationary
deterministic state with a fixed update for each observed symbol.
We use natural logarithms unless specified. Write $a_L\asymp b_L$
when their ratio stays between two positive constants.

For one signal the two directions can have different loss exponents.
\begin{theorem}\label{thm:fixed-hmm}
There is a stationary source with two hidden states and four symbols,
with all labelled transition probabilities at least $1/16$, for which
the optimal whole-future losses in the two time directions satisfy
\[
 d_L^{\to}\asymp L^{-5},\qquad d_L^{\leftarrow}\asymp L^{-9}.
\]
Both upper bounds are attained in order by a deterministic state
updated at each new symbol of the past.
\end{theorem}

The difference has a direct interpretation in bits. If $B(\varepsilon)$
is the least number of bits for the retained state needed to make the
loss at most $\varepsilon$, Theorem~\ref{thm:fixed-hmm} gives
\begin{equation}\label{eq:bits-for-accuracy}
 B^\to(\varepsilon)=\frac15\log_2(1/\varepsilon)+O(1),\qquad
 B^\leftarrow(\varepsilon)=\frac19\log_2(1/\varepsilon)+O(1).
\end{equation}
We charge the retained state. The source law, update and forecast
rules are given. The same relations hold with one update per symbol.
In fact Theorem~\ref{thm:online} shows for \emph{every} strictly
positive finite hidden Markov source that a deterministic recorder
can match any given summary's loss with only a bounded number of
extra bits, independent of accuracy.

\paragraph{Several signals.}
Section~\ref{sec:exact-resets} exhibits the four matrices.
Two symbols erase the old posterior distribution over hidden states.
The probability that the last reset occurred $n$ steps ago is
$2^{-n-1}$. Among the forecasts at that age the smallest gaps have
order $4^{-n}$ forward and $16^{-n}$ backward, as the digit
calculation in Appendix~\ref{app:parallel} shows. This makes reverse prediction
cheaper at high precision. For a large collection of independent
signals at fixed total error, the entropy of the exact forecasts
instead determines the cost per signal. In reverse time a reset
leaves an extra sign to remember. Theorem~\ref{thm:parallel}
quantifies the switch in ordering, and Theorem~\ref{thm:many}
shows exactly when the per-signal cost stays bounded. For positive
sources this happens precisely when a finite word erases the
past's influence on every future forecast. This property itself
survives time reversal.

\paragraph{When can reversal leave the exponent unchanged?}
The example depends on exact erasure. Suppose instead that each
symbol matrix $T^a$, whose entries give transition probabilities
for transitions emitting $a$, is positive and invertible. With two
hidden states, a posterior has just one free coordinate. The probability
of a word and the contraction of this coordinate determine a cost
that is unchanged by reversal.

\begin{theorem}\label{thm:reversible-power}
Let a stationary two-hidden-state source have a finite alphabet, a
non-i.i.d.\ observed law, and strictly positive, invertible symbol
matrices $T^a$. For a word $w$, write $p_w$ for its stationary
probability and $T_w$ for its matrix product in chronological order.
The function
\begin{equation}\label{eq:symmetric-pressure}
 P(s)=\lim_{n\to\infty}\frac1n\log\sum_{|w|=n}
      \left(\frac{|\det T_w|^2}{p_w^3}\right)^s
\end{equation}
has a unique zero $s_*\in(0,1)$. Put $\beta=1/s_*-1$.
Both directions admit deterministic memory updates with
excess loss $O(L^{-\beta})$.

In a given direction, let $K$ be the support of the posterior
probability of the first hidden state given the entire past, and
let $F_a$ be its update when the next observed symbol is $a$.
If the sets $F_a(K)$ are pairwise disjoint in that direction,
the optimal excess loss has order $L^{-\beta}$ there.
If this condition holds in either direction, both logarithmic
exponents $\lim_{L\to\infty}(-\log d_L)/\log L$ equal $\beta$.
\end{theorem}

This symmetry extends beyond disjoint images.
Theorem~\ref{thm:double-overlap} allows overlap in both directions
if distinct words still give quantitatively distinguishable update
functions. It gives a common loss $L^{-\beta_{\rm ov}+o(1)}$ in
the sense of a shared exponent, without asserting a shared leading
constant. Example~\ref{ex:double-overlap} has $\beta_{\rm ov}=2$
although the pressure bound above gives a smaller exponent.

\paragraph{Which assumptions matter?}
The example in Theorem~\ref{thm:fixed-hmm} has exact resets.
The two-state pressure formula in Theorem~\ref{thm:reversible-power}
requires invertible updates. Its matching lower bound uses disjoint
images in one direction. With overlapping images, the word separation
condition of Theorem~\ref{thm:double-overlap} replaces that argument
and invokes two dimension theorems. Neither condition is needed for
the many-recording estimate in Theorem~\ref{thm:scale}, which uses
positivity and takes the total error as fixed.

\paragraph{Imperfect resets.}
Arbitrarily close to the fixed example, invertible models have a
common exponent approaching $5$. Yet when the resets retain a small
dependence $\eta$ on the past, the faster reverse rate persists up
to $L$ of order $\eta^{-1/2}$. Section~\ref{sec:perturbations}
identifies the next regime and explains how the exponent can jump
while loss at each fixed budget stays continuous.

\paragraph{Relation to earlier work.}
Causal states identify histories with the same conditional future law
\cite{CrutchfieldEllisonMahoney,EllisonEtAl}. Their entropy can depend on
the reading direction \cite{EllisonEtAl,ThompsonArrow} and has a familiar
interpretation as memory per copy in parallel simulation \cite{Palsson}.
Here one fixed finite recorder must update on an external stream and
tolerate a prescribed \emph{total} prediction loss. We show how to recover
after the exact forecasts exceed its capacity. This gives the entropy
limit, its extension to exponentially small tolerances, and an ordering
opposite to the high-precision ordering for one signal.

Marzen and Crutchfield \cite[Theorem~1 and Section~5.3]{MarzenCrutchfield}
study predictive compression with a mutual information constraint
and compare both directions for a process with finitely many forecasts.
See also their correction \cite{MarzenCrutchfieldCorrection}.
Our constraint is on the number of states. For hidden Markov sources
their covering bound \cite{MarzenCrutchfieldDimensions} becomes quadratic
in the mesh under positivity (Theorem~\ref{thm:whole-future}).
Feng and Meng \cite[Sections~3--4]{FengMeng} study recursive prediction
and generation. We compare the best unrestricted summary directly with
a deterministic state updated from incoming symbols. We score the
forecast conditional on the state actually retained. This differs
both from scoring the output law averaged over private randomization
\cite{GaoGeneration} and from measuring a per-symbol divergence
rate \cite{YangEtAl}.

Pressure formulas for separated conformal quantization are classical
\cite{LindsayMauldin,RoychowdhuryQuantization}. For conformal Gibbs
measures with overlaps, Kesseb\"ohmer, Niemann and Zhu
\cite[Corollary~1.12]{KessebohmerNiemannZhu} use the projected
measure's R\'enyi spectrum. Our formula uses word counts preserved
by reversal. The converse allowing overlap uses Rapaport's preprint
\cite[Theorem~1.2]{RapaportAnalytic} and Feng--Hu
\cite[Theorem~2.8]{FengHu}. The reset and parallel results are
independent of those dimension theorems.

The link between quantization entropy and small mean-square error
goes back to rate-distortion dimension theory
\cite{KawabataDembo,GeigerKoch}. Jurgens and Crutchfield
\cite{StatDim,Ambiguity} study the dimension of a hidden process's
predictive states and the role of ambiguity. Here one fixed finite
memory must keep working indefinitely on external observations.
We give the bit count at the resolution set by the total error,
with a proof covering both arbitrary summaries and deterministic
updates. The formula for invertible two-state sources does not
require separating the images of different observations.

\section{Prediction loss and finite memory}\label{sec:setup}

\subsection{Prediction from a retained state}

A forecast $q$ of a symbol $Y$ incurs log loss $-\log q(Y)$.
Let $C$ contain all information from the past relevant to predicting
$Y$, and let $S$ be the retained state, possibly using independent
randomness. Write $p_C$ and $p_S$ for the corresponding conditional
laws. Since $Y$ is conditionally independent of $S$ given $C$,
$p_S=\E[p_C\mid S]$. Kullback--Leibler divergence
$\KL(p\Vert q)$ is the mean of $\log(p(Y)/q(Y))$ under $p$.
The expected excess loss of a forecast $q_S$ splits as

\begin{equation}\label{eq:prediction-decomposition}
 \E\KL(p_C\Vert q_S)
   =\E\KL(p_C\Vert p_S)+\E\KL(p_S\Vert q_S).
\end{equation}
Split $\log(p_C(Y)/q_S(Y))$ at $p_S(Y)$ and condition on $S$
in the second term. Thus $p_S$ is the best forecast from the state,
and the first term measures the loss of retaining only $S$.
Apply the same identity to finite future blocks and take the increasing
limit to define loss for the entire future. We use $R_L$ for a
next-symbol loss and $d_L$ for a whole-future loss.

An arbitrary summary of a past need not be updateable from its old
value and the next symbol. We impose this extra requirement only on
the constructions claimed to achieve the rates. An $L$-valued state
uses $\lceil\log_2 L\rceil$ bits; the known source law and the fixed
update and forecast rules are not charged to this budget.

\begin{proposition}[Continuity at a fixed memory budget]\label{prop:fixed-budget-continuity}
Fix a finite alphabet and $L\ge1$. Among strictly positive two-hidden-state
sources, $d_L^\to$ and $d_L^\leftarrow$ are continuous functions of the
labelled transition probabilities. Symbol matrices may be singular.
\end{proposition}

The proof is in Appendix~\ref{app:continuity-proof}. Thus the jumps below
concern asymptotic exponents as $L\to\infty$, rather than a loss at a fixed
budget.

\subsection{From hidden-state error to future prediction}\label{sec:hidden}
For a hidden Markov source, the past influences every future
block through the current distribution over hidden states.
Write $G$ for the finite set of hidden states and
$T^{x}_{gg'}$ for the probability of emitting $x$ and moving from
$g$ to $g'$. For $w=x_1\cdots x_\ell$, put
$T^w=T^{x_1}\cdots T^{x_\ell}$. Let $Y$ now be the conditional
distribution of the hidden state at time $0$ given the past. We
call this probability vector the mixed state and write $\mu$ for
its law on $\Delta_G$. The future law with starting distribution
$y$ is $P_y=\sum_gy_gP_g$, where $P_g$ is the future law starting
from $g$. Thus $P_Y$ is the forecast from the whole past. With one
hidden state the loss defined below is zero, so take $|G|\ge2$.
For a feature $S$ of the past with at most $L$ values, the loss is
\[
 d(S)=I(\text{past};\text{future}\mid S)
     =\mathbb E\,D_\infty\bigl(Y,\mathbb E[Y\mid S]\bigr),\qquad
 D_\infty(y,c)=\KL(P_y\Vert P_c).
\]
Write $d_L=\inf_S d(S)$ over features with at most $L$ values.
Here $|\cdot|$ is the Euclidean norm. Positivity gives the upper
quadratic bound, and (O) ensures that future words distinguish
hidden mixtures.

\begin{itemize}
\item[(P)] every entry of every $T^x$ is at least $\tau>0$;
\item[(O)] for some $\ell$ the vectors $T^w\mathbf 1$, $w\in\mathcal A^\ell$,
 span $\mathbb R^G$, so the distribution of that future block
 determines the starting mixture.
\end{itemize}
Under (O) the number
$\kappa=\min\{\sum_{w\in\mathcal A^\ell}|z\cdot T^w\mathbf 1|:\ |z|=1,\ \sum_gz_g=0\}$
is positive. The process ``mess3'' of
\cite{MarzenCrutchfieldDimensions} satisfies both conditions.

\begin{theorem}\label{thm:whole-future}
Assume \textup{(P)}.
\begin{enumerate}
\item Almost surely every coordinate of $Y$ is at least $\tau$. For
$y,c\in\Delta_G$ with each $c_g\ge\tau$ one has
$D_\infty(y,c)\le\tau^{-1}|y-c|^2$.
Under \textup{(O)}, the lower bound
$D_\infty(y,c)\ge\tfrac12\kappa^2|y-c|^2$ holds for all $y,c\in\Delta_G$.
\item $d_L=\inf_{c_1,\ldots,c_L\in\Delta_G}\int\min_kD_\infty(y,c_k)\,d\mu(y)$.
\item Partition $\Delta_G$ into cubes of side $\rho$ and let the
feature $S_\rho$ be the cube containing $Y$. Then
$d(S_\rho)\le|G|\rho^2/\tau$. Consequently, if the number of cubes
meeting the support of $\mu$ is at most $C\rho^{-D}$, a distortion
$\varepsilon$ is reached with at most
$C\,(|G|/(\tau\varepsilon))^{D/2}$ features, and with features of
entropy $H(S_\rho)$ at $\rho=(\tau\varepsilon/|G|)^{1/2}$.
\item Assume \textup{(O)}. If $\mu(B(y,\rho))\le A\rho^d$ for every $y$ in the support and
$\rho_0\le\rho\le1$, then
$d_L\ge\frac1{16}\kappa^2(2AL)^{-2/d}$ for
$1/(2A)\le L\le\rho_0^{-d}/(2A)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The mixed state after one more symbol $x$ is
$yT^x/(yT^x\mathbf 1)$. Its numerator has coordinates at least $\tau$
by (P) and its denominator is at most one. This gives the first
statement. The law $P_y$ is the image of the law $y$ of the hidden
state under a fixed Markov kernel, so by the data-processing
inequality
$D_\infty(y,c)\le\KL(y\Vert c)\le\sum_g(y_g-c_g)^2/c_g$, which is the
upper bound. Under (O), $D_\infty(y,c)$ is at least the
divergence of the laws of the first $\ell$ symbols, which assign the
probabilities $y\cdot T^w\mathbf 1$ and $c\cdot T^w\mathbf 1$ to $w$.
Pinsker's inequality and the definition of $\kappa$ give
$D_\infty(y,c)\ge\frac12\kappa^2|y-c|^2$.

For part~2, the law of the future given
$S=k$ is $P_{c_k}$ with $c_k=\mathbb E[Y\mid S=k]$, because
$y\mapsto P_y$ is affine. Hence
$d(S)=\mathbb ED_\infty(Y,c_S)\ge\mathbb E\min_kD_\infty(Y,c_k)$.
Conversely, for given centres let $S$ be an index minimizing
$D_\infty(Y,c_k)$. For each $\ell$ the identity
\eqref{eq:prediction-decomposition}, applied to the first $\ell$
symbols, shows that the conditional law given $S$ has divergence at
most that of the forecast $P_{c_S}$. Letting $\ell\to\infty$ gives
the identity for the whole future.

For part~3, the mean of $Y$ over a cube lies in the cube, so it
is within $\rho\sqrt{|G|}$ of every point of the cube, and its
coordinates are at least $\tau$. Apply the upper bound of the first
assertion. For part~4, take $\rho=\tfrac12(2AL)^{-1/d}$. A ball
of radius $\rho$ about a centre that meets the support lies in a ball
of radius $2\rho$ about a point of the support. Its mass is at most
$A(2\rho)^d=1/(2L)$, so at least half the mass is farther than $\rho$
from all $L$ centres. The quadratic lower bound gives
$d_L\ge\kappa^2\rho^2/4=\kappa^2(2AL)^{-2/d}/16$.
\end{proof}

The upper bound in part~3 is uniform over forecast lengths.
Marzen and Crutchfield \cite{MarzenCrutchfieldDimensions} use the
same cubes and obtain an exponent $D$ from a first-order bound.
Under the positivity assumption here, quadratic loss gives $D/2$. The lower bound matches this
exponent if (O) holds and the mass bound holds with $d=D$ at all
sufficiently small scales. If the cube partition has entropy
asymptotic to $d_1\log(1/\rho)$, the partition chosen in part~3
has entropy asymptotic to $\tfrac12 d_1\log(1/\varepsilon)$.

When (O) fails, the same dimension bounds apply to the projection of
$Y$ onto the space $V$ spanned by the vectors $T^w\mathbf1$ over all
words. The spans for words of length $\ell$ increase with $\ell$, so
a single length suffices to span $V$. For $z=\operatorname{proj}_V(y-c)$,
one has $P_y-P_c=\sum_g z_gP_g$, since the two signed measures agree
on cylinders. Write $\lambda=\sum_gP_g$ and $p_g=dP_g/d\lambda$. If
$c_g\ge\tau$ for every $g$, then
\[
 \KL(P_y\Vert P_c)
 \le \tau^{-1}\int\Bigl(\sum_g z_gp_g\Bigr)^2\,d\lambda
 \le \tau^{-1}|z|^2,
\]
since $\sum_g p_g=1$ and $\int p_g\,d\lambda=1$. The block map at the
spanning length is injective on $V$, so Pinsker's inequality gives a
lower bound by a positive constant times $|z|^2$. The bounds on the
number of features therefore apply to the projected distribution,
with the forecast in each cell still given by its mean.
A constant projection gives zero loss.

\subsection{The cost of updating a forecast}\label{sec:online}

A summary computed from a whole history can use a different partition
of histories at every accuracy. It is not clear that a predictor with
no access to discarded observations can keep up with that partition.
In fact the extra cost is bounded in bits.

\begin{theorem}[Updating costs a bounded number of extra bits]\label{thm:online}
For every finite hidden Markov source satisfying \textup{(P)}, there
is an integer $C$ depending only on the source such that, for every
$L\ge1$,
\[
                 d_{CL,\mathrm{on}}\le d_L\le d_{L,\mathrm{on}}.
\]
The first bound holds at the same loss, even if hidden states are
indistinguishable from future observations. The constant is uniform
at fixed alphabet and hidden-state sizes if $\tau$ in \textup{(P)}
and $\kappa$ in \textup{(O)} at a fixed block length are bounded
away from zero.
\end{theorem}

The device rounds the posterior to one of the forecast centres
only after a block of observations. Waiting long enough between
roundings makes the propagated error contract. A fixed number
of extra recent symbols, kept exactly, then reduces the error
by the constant needed to match the original loss. A short word
aligns the blocks without a clock. Appendix~\ref{app:online}
proves these assertions, including how the device starts from
the stationary past.

\section{How much storage do many recordings need?}\label{sec:exact-resets}
\label{sec:fixed-hmm}
\subsection{One signal at increasing precision}

We now give the fixed four-symbol source. Its reset symbols map every
prior hidden-state distribution to the same posterior. A direct
calculation places it in the separated reset family of
Appendix~\ref{app:reset-rates}, where Theorem~\ref{thm:reset-rates}
gives the matching bounds and the memory updates.

\begin{proof}[Proof of Theorem~\ref{thm:fixed-hmm}]
Use hidden states $+1,-1$ in that order. Let $A_+,A_-$ be the
labelled matrices for two continuation symbols and $B_+,B_-$ those
for two reset symbols. Set
\[
 (A_+,A_-,B_+,B_-)=\frac1{16}
 \left(
 \begin{pmatrix}3&1\\2&2\end{pmatrix},
 \begin{pmatrix}2&2\\1&3\end{pmatrix},
 \begin{pmatrix}3&3\\1&1\end{pmatrix},
 \begin{pmatrix}1&1\\3&3\end{pmatrix}
 \right).
\]
Their sum is doubly stochastic and reversal transposes the four
matrices. The parameters in Appendix~\ref{sec:reset-family} are
$p_1=p_2=r_1=r_2=1/4$, $t_1=-t_2=1/4$ and $h=1/2$.
The two continuation maps carry $[-1/3,1/3]$ into disjoint
subintervals. The contractions are equal, so Theorem~\ref{thm:reset-rates}
gives both rates and their deterministic updates.
The lower bounds use only the first future symbol, whereas the
upper bounds control the whole future. Thus the rates also hold
for every nonempty forecast block, with constants independent of
its length.
\end{proof}

The two posterior supports have box-counting dimensions $1/2$ and
$1/4$. A uniform cover gives only $L^{-4}$ and $L^{-8}$.
Each sharp rate gains one more power because the fine distinctions
are needed only after rare long runs. Appendix~\ref{app:fixed-check}
gives a numerical check.

\subsection{Which direction is cheaper when streams share memory?}
\label{sec:parallel}

Suppose a recorder receives one symbol from each of $k$ independent
copies at every step. It keeps a single state and forecasts their
joint future. Write $d_{L,k}$ for the optimal loss with $L$ states
and $B_k(\varepsilon)$ for the least number of bits at loss at most
$\varepsilon$. The tolerance is for the \emph{entire array}, with
no division by $k$ or by forecast length. The forecast need not
factor across copies. We give the results both for arbitrary summaries
and for stationary, deterministic updates on the incoming tuple.

\begin{theorem}[Reversal of the storage ordering]\label{thm:parallel}
For the source of Theorem~\ref{thm:fixed-hmm} the following hold
under either memory constraint.
\begin{enumerate}
\item For each fixed $k$, as $L\to\infty$,
\[
 d_{L,k}^{\to}\asymp_k L^{-(1+4/k)},\qquad
 d_{L,k}^{\leftarrow}\asymp_k L^{-(1+8/k)} .
\]
\item At any fixed total tolerance $\varepsilon>0$, as $k\to\infty$,
\[
 \frac{B_k^\to(\varepsilon)}{k}\longrightarrow 3,\qquad
 \frac{B_k^\leftarrow(\varepsilon)}{k}\longrightarrow 3+\Delta,
 \qquad 0.9940<\Delta<0.9942 .
\]
More generally, if
$-k^{-1}\log_2\varepsilon_k\to\gamma\in[0,\infty)$ with
$\varepsilon_k$ bounded above, both per-copy limits exist and the
reverse limit exceeds the forward limit by between $h_2(7/12)$ and
one bit, where $h_2$ is binary entropy in bits.
\end{enumerate}
\end{theorem}

Thus the cheaper direction depends on how accuracy is increased.
For a fixed number of copies, very small losses require distinguishing
rare, long runs. Their forecasts are closer together in reverse time.
For a large array at a fixed total tolerance, the frequent forecasts
matter. In forward time a reset erases its own sign. In reverse time
one must remember that sign as well as the subsequent run. The sign
costs almost a full bit per stream.

When is a bounded number of bits per stream possible?
Call the exact conditional law of the future the \emph{predictive
state}. A \emph{reset word} $w$ makes that law independent of the
past before $w$. Equivalently, for all finite words $u,v$,
\begin{equation}\label{eq:reset-test}
                 p_{uwv}p_w=p_{uw}p_{wv}.
\end{equation}
Indeed this is conditional independence on cylinders and hence on
the generated sigma fields. Reversing the words interchanges the
two sides of the time cut. Thus the existence of a reset word is
itself invariant under reversal.

\begin{theorem}[Storage per stream]\label{thm:many}
For any finite hidden Markov source satisfying \textup{(P)}, let
$\rho$ be the law of the predictive state. Take the tolerances
in part 2 of Theorem~\ref{thm:parallel}. Under either memory constraint,
the following dichotomy holds.
\begin{enumerate}
\item With a reset word, $\rho$ is concentrated on countably many
states and
\begin{equation}\label{eq:parallel-rate}
 \lim_{k\to\infty}\frac{B_k(\varepsilon_k)}{k}
 =\inf_{0<s<1}\frac{\log_2\sum_z\rho(z)^s+s\gamma}{1-s}.
\end{equation}
For $\gamma=0$ the limit is the Shannon entropy of $\rho$ in bits.
\item Without a reset word, $\rho$ has no atoms and the limit is
infinite.
\end{enumerate}
\end{theorem}

Consequently bounded storage per stream is possible either in both
directions or in neither. A reset word need only erase differences
visible in future observations. If every symbol matrix is invertible,
then so is its action on the invariant space $V$ of
Section~\ref{sec:hidden}. Two different predictive states cannot
merge, so a dependent source in this class has no reset word.

The expression in~\eqref{eq:parallel-rate} comes from fixed-length
source coding with an error exponent \cite{CsiszarKorner}.
Two steps make it applicable here. A small predictive loss must
distinguish sufficiently many different joint future laws.
Conversely, if the exact tuple no longer fits, the recorder must
regain its information from incoming symbols alone.
Appendix~\ref{app:parallel} proves both theorems. The constant in
Theorem~\ref{thm:online} can depend on $k$, so that theorem alone
would not justify the large-array limit.

\paragraph{When the error allowance falls especially fast.}
For the example in Theorem~\ref{thm:parallel}, denote the two
limits in \eqref{eq:parallel-rate} by $R_\to(\gamma)$ and
$R_\leftarrow(\gamma)$. First let the number of streams tend to
infinity at fixed $\gamma$. Then, as $\gamma\to\infty$,
\begin{align*}
 R_\to(\gamma)&=\gamma+2\log_2\gamma+2\log_2 e-1+
                       O((\log\gamma)/\gamma),\\
 R_\leftarrow(\gamma)-R_\to(\gamma)
   &=2\log_2 \E(\sqrt p+\sqrt{1-p})+O(1/\gamma).
\end{align*}
Here $p=1/2+\frac14\sum_{j\ge1}\epsilon_j4^{-j}$ with independent
fair signs. Thus even in this order of limits the extra cost of
remembering the reset sign stays bounded away from zero.

Indeed the word probabilities in Appendix~\ref{app:parallel} give
$\sum_w\rho_\to(w)^s=2^{-s}/z$ for $1/2<s<1$, where
$z=1-2^{1-2s}$. In reverse multiply this expression by
\[
 M(s)=\sum_{n\ge0} z(1-z)^n\,\E[p_n^s+(1-p_n)^s],
\]
where $p_n$ stops the series for $p$ at $n$. The expectations and
their $s$-derivatives differ from the infinite versions by $O(4^{-n})$
uniformly, since $5/12\le p_n,p\le7/12$. Subtracting the infinite
version inside this geometric average proves that $M'$ is bounded
and $M(s)=\E(\sqrt p+\sqrt{1-p})+O(z)$ at the left endpoint.

For either direction the objective tends to infinity at both ends
when $\gamma>0$. Its minimizers tend to $1/2$ since the objective
is at least $s\gamma/(1-s)$ and $s=1/2+1/\gamma$ costs
$\gamma+O(\log\gamma)$. In the forward direction differentiation
at a minimum gives
\[
 \gamma-1=\log_2 z+2(1-s)(1-z)/z .
\]
Since $2(1-s)=1+\log_2(1-z)$, this gives
$z^{-1}=\gamma+\log_2\gamma+\log_2 e+O((\log\gamma)/\gamma)$
by first noting $z^{-1}=\gamma+\log_2(1/z)+O(1)$.
Substitute in the minimum $2/z-\gamma-1$ to get the first formula.
The reverse derivative adds a bounded term to the stationarity
equation, so both minimizers have $z=O(1/\gamma)$. Evaluating the
difference $\log_2 M(s)/(1-s)$ at these two minimizers bounds the
difference of minima from above and below, giving the second formula.

The limiting difference is strictly smaller than the penalty
$\Delta$ at a fixed total tolerance. To see this, put $u=2p-1$.
Then $\E u^2=\frac14\sum_{j\ge1}16^{-j}=1/60$. Also
\[
 \frac{\sqrt{1+u}+\sqrt{1-u}}2
 =\sqrt{\frac{1+\sqrt{1-u^2}}2}\le 1-u^2/8 .
\]
Hence the limiting penalty is at most $1-1/(240\ln 2)$.
The entropy estimate in Appendix~\ref{app:parallel} gives
$\Delta\ge1-36/(35\cdot248\ln 2)$. The decrease is therefore
at least $1/(52080\ln 2)$ bits per stream.

In fact the limit lies between $0.9939$ and $0.9940$ bits.
The even binomial coefficients in the last square-root average
after the constant term are negative and decrease in magnitude.
Since $|u|\le1/6$, the expected loss beyond $u^2/8$ is at most
$(5/128)\E u^2/35$ by a geometric sum starting at $u^4$.
Thus with $x=1/480+5/(128\cdot35\cdot60)$ the limit is at least
$1-2x/((1-x)\ln 2)$, using $\ln(1-x)\ge-x/(1-x)$.
The two decimal bounds follow from $0.693<\ln 2<0.694$.

\subsection{How fast does the cost grow without a reset?}\label{sec:scale}

Suppose the recorder follows 100 independent signals and we add
another 300. At the same total loss, a typical signal now has only
a quarter of its previous error allowance. A small error in a
predicted probability costs roughly its square in log loss. This
suggests cutting the grid spacing in half. But recording the grid
address of every stream at full length could waste many bits.
Most streams may occupy only a small part of the grid.

Let $P$ be orthogonal projection on
$V=\operatorname{span}\{T^w\mathbf1:w\text{ a finite word}\}$.
For one stream write $Y_t$ for its hidden distribution given the
past through time $t$, and $Z_t=PY_t$. Keeping $Z_t$ suffices since
it gives every future word probability. Define, with entropy in bits,
\[
 \mathcal H(r)=H_2(\lfloor r Z_0\rfloor),\qquad r\ge1 ,
\]
where the floor is taken coordinate by coordinate. This is the
average information needed to identify the occupied grid cell.
Multiplying $r$ by a fixed factor changes the entropy by a bounded
amount, since each cell meets a bounded number of cells of the other grid.

\begin{theorem}[Memory at the required resolution]\label{thm:scale}
For every fixed finite hidden Markov source satisfying \textup{(P)}
and every fixed $\varepsilon>0$, the minimum storage in bits satisfies
\begin{equation}\label{eq:scale}
 B_k(\varepsilon)=
 k\,\mathcal H\big(\sqrt{k/\varepsilon}\big)+O(k).
\end{equation}
The same estimate holds for arbitrary summaries and for stationary
deterministic updates, even when the forecast is allowed to couple
all streams. More generally, for $0<\varepsilon\le C_0$ and
$u=\log_2(k/\varepsilon)=o(k)$, we have
\[
 -Ck\le B_k(\varepsilon)-k\mathcal H(\sqrt{k/\varepsilon})
 \le C(k+\sqrt{k}\,u^{3/2}).
\]
Constants can depend on the source and $C_0$.
\end{theorem}

If $d=\lim_{r\to\infty}\mathcal H(r)/\log_2 r$ exists, it is
called the information dimension of the observable forecast.
In the same range of tolerances this gives
\begin{equation}\label{eq:scale-d}
 \frac{B_k(\varepsilon)}{k\log_2(k/\varepsilon)}\longrightarrow \frac d2 .
\end{equation}
At fixed tolerance the corresponding lower and upper limits hold
even when $d$ does not exist, using the lower and upper information
dimensions. Indeed consecutive values of $\sqrt{k/\varepsilon}$
then have bounded ratios. For discrete forecasts with finite entropy,
\eqref{eq:scale} alone does not determine the constant cost per
stream. The reset formula addresses that finer question.
For dependent observations and invertible symbol matrices,
Appendix~\ref{app:scale} proves $B_k(\varepsilon)=\Theta(k\log k)$
at fixed tolerance in both directions, for any number of hidden states.

\subsection{The role of the last symbol}\label{sec:ambiguity}
For a two-state source let $Y_t^{(1)}$ denote the posterior probability
of the first hidden state. Imagine being told its exact value immediately
after an observation. How much uncertainty remains about which symbol
just arrived? Following Jurgens and Crutchfield~\cite{Ambiguity},
measure this uncertainty by
\[
 a=H_2(X_0\mid Y_0^{(1)}).
\]
For invertible updates the symbol and the current posterior recover the
preceding posterior, so this also measures ambiguity about the pair.
Define the entropy rate $h=H_2(X_0\mid X_{<0})$ and put
\[
 \chi=\sum_x p_x\log_2(1/|\det T^x|)-2h,\qquad
 p_x=\Pr(X_0=x).
\]

\begin{theorem}[Cost in each time direction]\label{thm:ambiguity}
Assume two hidden states, strictly positive invertible symbol
matrices and dependent observations. In either reading direction,
$\chi>0$, the information dimension exists, and
\begin{equation}\label{eq:ambiguity}
 d=\frac{h-a}{\chi},\qquad
 B_k(\varepsilon)=\frac{h-a}{2\chi}\,k\log_2 k+o(k\log k)
 \quad(\varepsilon>0\ \text{fixed}).
\end{equation}
No separation of the posterior sets is required. Both $h$ and $\chi$
are invariant under reversal. Thus the forward cost minus the
reverse cost, divided by $k\log_2 k$, tends to
$(a^\leftarrow-a^\to)/(2\chi)$.

In a direction in which the images of the posterior support under
distinct letters are disjoint, $a=0$ and the remainder in the
storage formula is $O(k)$. In particular, if the images are disjoint
in both directions, the two costs differ by at most $O(k)$.
\end{theorem}

The entropy divided by contraction, with an ambiguity correction,
has a history in the dimension theory of predictive states
\cite{StatDim,Ambiguity,FengHu}. We give a direct proof in this
two-state setting. Our use of this dimension concerns a fixed
number of available memory states, charged even during recovery
from an overflow. The comparison does not assume or demonstrate
that the two ambiguity rates must differ.

\paragraph{A signal with an arrow of time.}
Label the hidden states $i,j=\pm1$, the symbols $x=1,2,3$, and set
\begin{equation}\label{eq:threeletter}
 T^x(i,j)=\frac{1+tij+u_xi+v_xj}{6},\qquad
 t=\frac1{100},\quad
 u=(-1/3,0,1/3),\quad v=(0,1/3,-1/3).
\end{equation}
The entries are positive, the hidden stationary law is uniform,
and the determinants are $(t-u_xv_x)/9>0$.
The probability of $12$ is $1/9$ but that of $21$ is $8/81$.
In the coordinate $z=2Y^{(1)}-1$ with $+1$ listed first,
the update sends $z$ to $(v_x+tz)/(1+u_xz)$.
For the reverse model interchange $u$ and $v$. In both directions,
on $[-1,1]$ the image with centre zero lies inside $[-0.015,0.015]$,
and the other two lie respectively below $-0.24$ and above $0.24$.
The images are disjoint. The signal can be distinguished from its
reverse by counting pairs of letters, yet its two leading memory
costs coincide. In both directions
\[
 0.144979582 < \lim_{k\to\infty}
 \frac{B_k(\varepsilon)}{k\log_2 k}
 < 0.144979583 .
\]
For reproducibility, put $D=\sum_x \log_2(1/|\det T^x|)/3$.
The coefficient $h/[2(D-2h)]$ increases with $h$. The bounds
use only four earlier letters. With $G_0$ the hidden state
immediately before those letters,
\[
 H_2(X_5\mid X_{1:4},G_0)\le h\le H_2(X_5\mid X_{1:4}).
\]
Indeed adding the hidden state removes the effect of all earlier
observations. Compute these two sums by multiplying the matrices
in~\eqref{eq:threeletter}, starting from each pure state with
weight $1/2$ on the left and from their mixture on the right.
The accompanying \texttt{check\_scale.py} uses rational bounds:
after reducing $p$ to $[1/2,1]$ by powers of two, put $z=(1-p)/(1+p)$.
Approximate $-\log p$ by $2\sum_{j=0}^{17} z^{2j+1}/(2j+1)$.
The remainder lies between zero and $2z^{37}/[37(1-z^2)]$.
The same rule bounds $\log 2$. The proofs of the two theorems
begin in Appendix~\ref{app:scale}.

\section{Invertible updates and a common exponent}\label{sec:invertible}

For a row posterior $(y,1-y)$, a word $w$ sends it to
$(y,1-y)T_w/((y,1-y)T_w\mathbf1)$. In the probability coordinate,
the derivative of its first component has absolute value
\[
 \frac{|\det T_w|}{((y,1-y)T_w\mathbf1)^2}.
\]
Positivity keeps the stationary posteriors in a compact subinterval
of $(0,1)$. On that interval the denominator is uniformly comparable
to $p_w^2$, independently of the word length. Thus the posterior
interval after $w$ has diameter comparable to
$R_w=|\det T_w|/p_w^2$. Its contribution to squared prediction error
is measured by
\[
 W_w=p_wR_w^2=|\det T_w|^2/p_w^3.
\]
This is the weight in Theorem~\ref{thm:reversible-power}.

The proof selects a variable number of recent symbols: stop once the
word's weighted squared diameter falls below a chosen threshold.
The zero $s_*$ of~\eqref{eq:symmetric-pressure} implies that a threshold
$\delta$ gives order $\delta^{-s_*}$ retained words and loss at most
order $\delta^{1-s_*}$. Eliminating $\delta$ gives the power
$\beta=1/s_*-1$. The stopping words also provide a state that can be
updated after each new symbol. If the posterior sets for distinct
last symbols are disjoint, their descendants supply enough separated
forecasts to force the same lower bound.

If $\Pi$ is the diagonal matrix of stationary hidden probabilities,
time reversal replaces $T^a$ by $\Pi^{-1}(T^a)^{\mathsf T}\Pi$.
It preserves the probability and determinant of a word when the word
is reversed. Hence both directions have the same word weights and
the same pressure upper bound. With disjoint posterior sets, the
lower bound counts a separate region for each stopped word.
Overlapping images can put several words in the same region. To
account for this, we group words of the same length by their
probability and contraction rate.

\subsection{The exponent when both posterior sets overlap}

Use log odds $x=\log(y/(1-y))$ for the probability $y$ of the
first hidden state. In each direction, let $J$ be a compact interval
whose interior contains the stationary prior in this coordinate and
the images of all possible incoming posteriors under each symbol. Write $F_w$ for the posterior
update for a word. We say the word maps are \emph{exponentially separated}
if for some $c\in(0,1)$ and infinitely many $n$,
\begin{equation}\label{eq:word-map-separation}
 \sup_{x\in J}|F_u(x)-F_v(x)|\ge c^n
 \quad\text{for all distinct words }u,v\text{ of length }n .
\end{equation}
This condition compares functions of the incoming posterior in the
log-odds coordinate. It allows the two images $F_u(J)$ and $F_v(J)$ to intersect.

\begin{theorem}\label{thm:double-overlap}
Suppose the source satisfies the hypotheses of
Theorem~\ref{thm:reversible-power} and the word maps are exponentially
separated in at least one direction. For each $m$, put the length-$m$
words in classes indexed by
\[
 u=\lfloor-\log p_w\rfloor,\qquad
 t=\lfloor-\log R_w\rfloor,\qquad
 R_w=|\det T_w|/p_w^2 .
\]
For each class write $h=\log(\text{number of words in the class})$.
For sufficiently large $m$ the minimum below is well defined. Then
\begin{equation}\label{eq:overlap-exponent}
 \beta_{\mathrm{ov}}=\liminf_{m\to\infty}
     \min_{\text{classes with }h>0}\frac{2t+u-h}{\min\{h,t\}}
 \quad\text{belongs to }[2,\infty).
\end{equation}
In both directions the optimal loss is $L^{-\beta_{\mathrm{ov}}+o(1)}$,
for arbitrary summaries of the past and for stationary deterministic
memories updated after each symbol.
\end{theorem}

Reversing a word preserves its class, so the formula is the same
in the two directions. The numerator accounts for squared error at
scale $e^{-t}$ and for the total probability of a class. The
denominator limits the logarithmic count of distinct positions at
that scale by both the word count and the number of intervals of
length $e^{-t}$ that fit on a line. Appendix~\ref{app:double-overlap}
proves both bounds using Theorem~\ref{thm:online} for the updates. In
particular, algebraic symbol matrices satisfy
\eqref{eq:word-map-separation} if no two distinct words of the same
length induce the same fractional linear map.

The entropy divided by contraction in this proof also appears in
the dimension formula for self-similar measures on the line
\cite{OpenAI148,KittleKogler}. That formula handles exact coincidences
of affine maps. Our posterior maps are fractional linear, and their
probabilities can depend on the incoming state. We use an independent
block law only to locate separated forecasts, and charge their
probabilities under the original source.

\begin{example}\label{ex:double-overlap}
There is a nonreversible source with three observed symbols and
strict overlap of the posterior sets in both directions. Its
word maps satisfy~\eqref{eq:word-map-separation}. Its common
loss exponent is $2$, and its pressure exponent $1/s_*-1$ is
strictly smaller. See Appendix~\ref{app:overlap-example}.
\end{example}

\section{The effect of imperfect resets}\label{sec:perturbations}

\subsection{Nearby sources with a common exponent}

A rank-one reset erases the previous posterior exactly. If the reset
retains even a small dependence on that posterior, two limits become
relevant. We first perturb the source and let the memory budget
grow with the new source held fixed. We then let the perturbation
shrink as the budget grows.

\begin{theorem}\label{thm:perturbation}
Every entrywise neighborhood of the source in
Theorem~\ref{thm:fixed-hmm} contains an open set of positive
two-hidden-state sources with all four symbol matrices invertible
and
\[
 d_L^\to\asymp L^{-\beta},
 \qquad d_L^\leftarrow\asymp L^{-\beta}
\]
for a common exponent $\beta$ in each source. Both upper bounds
are attained by deterministic memory updates. The sources can
be chosen converging to the original one with $\beta\to 5$.
\end{theorem}

Appendix~\ref{app:nearby-proof} constructs the nearby separated
sources and uses Theorem~\ref{thm:reversible-power} for their rates.
\subsection{Changing only the resets}

We next keep the continuation matrices fixed. In the formulas below,
mass and contrast coordinates mean the orthonormal basis
$e_0=(1,1)/\sqrt2$, $e_1=(1,-1)/\sqrt2$. This change of basis
preserves transposition under time reversal. The symbols that
previously reset the posterior now retain a small dependence on it.
Their images overlap in forward time, so the preceding lower-bound
argument needs a replacement.

\begin{proposition}\label{prop:reset-only}
In the fixed source of Theorem~\ref{thm:fixed-hmm}, keep the
continuation matrices and replace the resets, in mass and contrast
coordinates, by
\[
 B_\sigma(\eta)=\frac14\begin{pmatrix}1&0\\ \sigma/2&\eta\end{pmatrix},
 \qquad \sigma=\pm1,\quad 0<\eta\le1/32.
\]
There is a set of Hausdorff dimension zero such that for every
$\eta$ outside it, including all rational $\eta$ in this interval,
there is a common exponent $\beta_\eta<5$ with
\[
 d_L^\to=L^{-\beta_\eta+o(1)},
 \qquad d_L^\leftarrow=L^{-\beta_\eta+o(1)}
 \qquad(L\to\infty).
\]
A deterministic update attains the upper bound $O(L^{-\beta_\eta})$
in each direction. Along these parameters as $\eta\downarrow0$,
\begin{equation}\label{eq:reset-perturb-asymp}
 5-\beta_\eta\sim
 \frac{6\cdot 4^{-1/6}}{\log 2}
 \E\!\left[\sum_{\sigma=\pm1}(1+\sigma X/2)^{-1/2}\right]
 \eta^{1/3},
 \qquad X=\sum_{j\ge1} \varepsilon_j4^{-j},
\end{equation}
where the $\varepsilon_j$ are independent fair signs.
The coefficient is approximately $13.8280$.
\end{proposition}

Appendix~\ref{app:fixed-reset-proof} uses separation of finite word
maps, allowing overlapping posterior sets. For every $0<\eta\le1/32$,
it also bounds the upper logarithmic reverse exponent by $5$,
including at possible exceptions in Proposition~\ref{prop:reset-only}.

\subsection{Letting the reset error and memory budget vary together}

At fixed $\eta$, Proposition~\ref{prop:reset-only} concerns the
eventual exponent as $L\to\infty$. How large must $L$ be before
the perturbation changes the reverse rate $L^{-9}$? For this
question we need bounds uniform in both $L$ and $\eta$.

\begin{theorem}\label{thm:reset-window}
For the perturbation in Proposition~\ref{prop:reset-only}, take
$0<\eta\le1/32$ and $L\ge2$. For each fixed $M>0$,
\[
 d_L^\to(\eta)\asymp_M L^{-5}\qquad (\eta^{1/3}\log L\le M).
\]
In particular this holds for $L\le\eta^{-A}$ as $\eta\downarrow0$
for every fixed $A>0$. In reverse,
\[
 d_L^\leftarrow(\eta)\asymp_M L^{-9}\qquad (L\sqrt\eta\le M).
\]
There is also an absolute lower bound
$d_L^\leftarrow(\eta)\gg L^{-9}+\eta L^{-7}$.
Thus $L^9d_L^\leftarrow(\eta)$ tends to infinity whenever
$L\sqrt\eta$ tends to infinity. Both upper bounds are attained
in order by a deterministic memory with at most $L$ states,
updated after each symbol.
\end{theorem}

The proof in Appendix~\ref{app:budget-proof} allocates fewer
centres to the pre-reset posterior as a run grows. Uniformity in
Theorem~\ref{thm:online} turns this allocation into a recorder.
Beyond the threshold, parts of two successive runs affect the
forecast at comparable precision.

\begin{theorem}\label{thm:post-reset}
For the source of Proposition~\ref{prop:reset-only}, fix $1/2<A\le2$
and take $L=\lfloor\eta^{-A}\rfloor$. Then
\[
 \lim_{\eta\downarrow0}\frac{\log d_L^\leftarrow(\eta)}{\log\eta}
       =\frac{19A+4}{3}.
\]
The same limit holds when memory must update one symbol at a time.
\end{theorem}

For example, at $L=\lfloor1/\eta\rfloor$ the reverse loss is
$L^{-23/3+o(1)}$, while the forward loss still has order $L^{-5}$.
The proof in Appendix~\ref{app:beyond-proof} gives the exponent for
every sequence $\eta\downarrow0$. A leading constant and the reverse
exponent for $A>2$ remain open.

\section*{Discussion}

Reversal changes two different features of prediction. It changes
the spacing between rare forecasts and the probabilities of typical
ones. In the same source, the first effect favours reverse prediction
and the second favours forward prediction. This resolves the apparent
discrepancy between a high-precision state count and the entropy of
predictive states. The comparison charges retained information for a
known source. Learning, numerical precision and the physical work
needed for an update are separate questions.

For many streams the cost of keeping forecasts current is at most a
bounded number of additional bits per stream at fixed total loss.
In two hidden states, the leading difference between directions
can only come from the ambiguity about the last symbol.
Can the two ambiguity rates differ for strictly positive invertible
two-state models? This is separate from the question of the
one-stream loss exponent.

Theorem~\ref{thm:online} removes the recursive constraint at the
level of exponents for a fixed positive source. The open issue for
invertible updates is geometric. Do the exponents agree without
exponential separation, or with more than two hidden states where
different directions contract at different rates? For the reset
source, a further question is where the ordering switches when both
precision and the number of copies grow beyond the range of
Theorem~\ref{thm:parallel}.

\section*{Acknowledgments}
OpenAI Codex and Anthropic Claude assisted with developing and checking
proofs, numerical code and calculations, and with drafting and revision. The author is responsible for the statements,
proofs, citations and computations.

\appendix
\section{Proofs of the memory bounds}

We first give the reset-family result used to prove the fixed example.
The remaining parts prove symmetry, continuity and the perturbation
bounds, followed by the common exponent for overlapping posterior
sets. Appendices~\ref{app:online}--\ref{app:ambiguity} prove the
general update theorem and the results for independent streams.

\subsection{A reset family and its rates}\label{sec:reset-family}\label{app:reset-rates}

This family contains the fixed source of Theorem~\ref{thm:fixed-hmm}.
We state the general rates and prove them below, including the
deterministic memory updates needed for the operational upper bounds.

Let the two hidden states be $g=\pm1$. The observed labels are two
continuations $A_1,A_2$ and two resets $B_\sigma$, $\sigma=\pm1$.
Choose $p_1,p_2>0$ with $p=p_1+p_2<1$, set $v=(1-p)/2$, and take
$0<r_i<1$, $t_1t_2<0$, $p_1t_1+p_2t_2=0$, and $0<h<1$. The
entries for transitions from $g$ to $g'$ are
\[
 T^{A_i}_{gg'}=\frac{p_i}{2}\bigl(1+g'(t_i+r_i g)\bigr),\qquad
 T^{B_\sigma}_{gg'}=\frac v2(1+\sigma h g).
\]
Assume $|t_i|+r_i<1$. Assume also that there is a closed interval
$I\subset[-1,1]$ containing zero such that both maps
$f_i(x)=t_i+r_i x$ send $I$ into itself and $f_1(I)$ and $f_2(I)$
have positive distance.
The sum of the labelled matrices is doubly stochastic, with
$(g,g')$ entry $(1+gg'\sum_i p_i r_i)/2$. The stationary hidden
law is uniform, and reversal transposes the labelled matrices.

Only the continuation probabilities and contraction factors enter the
exponent formula.

\begin{theorem}\label{thm:reset-rates}
For $a=2,4$, let $s_a\in(0,1)$ be the unique solution of
\[
 (p_1r_1^a)^{s_a}+(p_2r_2^a)^{s_a}=1,\qquad
 \beta_a=s_a^{-1}-1 .
\]
Then $\beta_4>\beta_2$ and
\[
 d_L^\to\asymp L^{-\beta_2},\qquad
 L^{-\beta_4}(\log L)^{-\beta_4/2}\ll d_L^\leftarrow\ll L^{-\beta_4}
 \quad (L\ge2).
\]
The matching order $d_L^\leftarrow\asymp L^{-\beta_4}$ holds for
every $h\in(0,1)$ if
\[
 \frac{\log p_1}{\log r_1}\ne\frac{\log p_2}{\log r_2}
 \qquad\text{or}\qquad
 \frac{\log r_1}{\log r_2}\in\mathbb Q.
\]
For any fixed choice of the other parameters, the set of $h$ where
this matching order can fail has Hausdorff dimension at most
$D$, where $r_1^D+r_2^D=1$ and $D<1$.
All upper bounds can be achieved by deterministic updates of the
retained state as each symbol of the past arrives.
\end{theorem}

For instance $p_1=3/10$, $p_2=1/5$, $t_1=1/5$, $t_2=-3/10$,
$r_1=1/4$, and $r_2=1/5$ satisfy the hypotheses with
$I=[-1/2,1/2]$. The logarithms of the contractions are
incommensurate and the two ratios involving $p_i$ differ.
Thus the powers are about $5.3307$ and $9.6448$, with matching
bounds at every reset strength. The exponent equation has the
same form as for the quantization of self-similar probabilities
\cite{GrafLuschgy,GrafLuschgyDimension}. In reverse, one must also
bound collisions between forecasts whose continuation words have
different contraction products.

\begin{proof}[Proof of Theorem~\ref{thm:reset-rates}]
We first list the possible forecasts and their probabilities after a
reset. This turns the prediction loss into a squared approximation
error. We then choose how many continuation letters to retain and
count the forecasts that any smaller memory must miss.

Write $x$ for the conditional mean of the hidden sign. Forward,
$A_i$ has probability $p_i$ and sends $x$ to $f_i(x)$, and
$B_\sigma$ has probability $v(1+\sigma h x)$ and sends $x$ to zero.
In reverse, $B_\sigma$ has probability $v$ and sends $x$ to
$\sigma h$. The reverse $A_i$ has probability $p_i(1+t_i x)$
and sends $x$ to $r_i x/(1+t_i x)$. The chance of any continuation
is $p$ in both directions.

All transition entries have a positive lower bound. The future law
is a mixture of the two future laws started from a hidden sign.
Data processing bounds the KL divergence between two such mixtures
by the KL divergence between their initial hidden distributions,
which is at most a constant times the squared difference of their
coordinates on the convex hull of the posterior range. In forward
time the probability of $B_+$ is affine with nonzero slope in $x$.
In reverse the probability of $A_1$ has the same property. The
one-symbol Pinsker inequality therefore bounds the whole-future KL
below by a constant times squared distance. On each set of histories
with a common retained state, the conditional mean gives the
best forecast and is the least-squares centre. This reduces
both problems to approximating the posterior mean by a finite set
of points on the line.

For a continuation word $w=i_1\cdots i_k$, put
\[
 P_w=\prod_{j=1}^k p_{i_j},\quad
 R_w=\prod_{j=1}^k r_{i_j},\quad
 b_w=f_{i_1}\circ\cdots\circ f_{i_k}(0).
\]
There is almost surely a last reset in the past. Listed most
recent first, the forward word since the reset gives the atom $b_w$
with mass $(1-p)P_w$. Listed in chronological order, the reverse
word and last reset sign give
\[
 \frac{aR_w}{1+a b_w}\quad\text{with mass}\quad vP_w(1+a b_w),
 \qquad a=\sigma h.
\]
The latter identity follows by iterating the reciprocal update.
The factors in the reverse word probability telescope. The masses
are comparable to $P_w$ since $|b_w|\le1$.

\emph{Choosing a memory from the continuation words.}
We use a stopping rule on the binary tree of continuation words.
For any fixed weights $\omega_1,\omega_2\in(0,1)$ and $s>0$ with
$\sum_i\omega_i^s=1$, stop a word at the first prefix $u$ with
$\omega_u=\prod_{i\in u}\omega_i\le\delta$, where $0<\delta<1$.
The stopping words partition the infinite words under the product
law with probabilities $\omega_i^s$. Their weights satisfy
$\min_i\omega_i\,\delta<\omega_u\le\delta$, so there are
$\asymp\delta^{-s}$ stopping words. There are also $O(\delta^{-s})$
nodes with $\omega_u>\delta$, since every internal node has two
children.

For the forward rate use $\omega_i=p_i r_i^2$. Keep words that end
before stopping exactly, and group the rest by their stopping
prefix. A group for $u$ has mass $P_u$ and diameter $O(R_u)$,
so the total error is $O(\delta^{1-s_2})$. For the converse,
use the atom at each stopping word. Distinct stopping words are
prefix-incomparable. If they have common prefix $z$, their points
are separated by at least a fixed multiple of $R_z$, by separation
of the two image intervals. Thus balls of radii $cR_u$ about
these atoms are pairwise disjoint for a fixed $c>0$. A ball missed by every forecast centre
costs at least a constant times $\omega_u\asymp\delta$. Choose
$\delta$ so that at least $2L$ stopping words occur to obtain the
matching lower bound.

For the reverse upper bound, group words by their two letter
counts. For each fixed count vector the product $R_w$ is fixed.
For words in that class sharing a prefix $u$, with $n$ remaining
letters, the mass is $O(P_up^n)$ by summing the weights over all
$n$-letter suffixes. The diameter of the
reverse means is $O(R_u^2 r_{\max}^n)$, since $b_w$ varies by
$O(R_u)$ and $R_w\le R_u r_{\max}^n$. Put
$W_u=P_u R_u^4$ and $b=p r_{\max}^2<1$. The contribution of the
cell is $O(W_u b^n)$.

Merge all words of length at least $K$ into a single state at
zero, choosing $K=O(\log(1/\delta))$ with $b^K\le\delta$.
The tail error is $O(\delta)$. For each count vector of length
less than $K$ and each reset sign, split a prefix with $n\ge1$
remaining letters only when $W_u b^n>\delta$. A complete word is
kept exactly. For a fixed $n$, there are at most $n+1$ remaining
count vectors. The tree bound with weights $p_i r_i^4$ gives at
most
\[
 O\left(\delta^{-s_4}\sum_{n\ge1}(n+1)b^{n s_4}\right)
\]
splits in total. There are $O(K^2)$ roots, and each split adds at most one leaf to
the total. Thus the number of cells is $O(\delta^{-s_4})$ and their
total error is $O(\delta^{1-s_4})$.

The forward state is updated by prepending the new symbol and
stopping again. A prefix that has already stopped has even smaller
weight after a new symbol is prepended. The reverse state before the
tail stores the counts, reset sign, and the chosen prefix. After
a new continuation, the test weight $W_u b^n$ for every already
known prefix decreases. If the old word was truncated, the new
stopping prefix is already available. If it was stored exactly,
the next symbol is appended before applying the test. The tail
state stays fixed on a continuation, and a reset starts a new
record in either direction. This proves the updating
claim. Finally $p_i r_i^4<p_i r_i^2$ implies $s_4<s_2$.

\emph{Reverse lower bounds.}
Stop with weights $\omega_i=p_i r_i^4$ at $\delta=e^{-m}$,
where $m$ is a positive integer, and write $s=s_4$.
Use only the atoms with positive reset sign. For a stopping word
$w$, place an interval of radius $cR_w^2$ about
$x_w=hR_w/(1+hb_w)$. Its atom has mass comparable to $P_w$.
If the interval misses all $L$ forecast centres, the squared
error from this word is $\gg P_w R_w^4\asymp e^{-m}$.
We choose $c>0$ small enough that every point in the interval is
comparable to $R_w$. Intervals for words of the same product $R_w$ are
disjoint: at their longest common prefix $z$, the two
$b$-values are separated by at least a constant times
$R_z\ge R_w$, and the derivative of $hR_w/(1+hb)$ has magnitude
comparable to $R_w$. All these comparisons can be made uniform
for $h$ in a compact subinterval of $(0,1)$.

For a bound valid for every parameter choice, take the Bernoulli
law with letter probabilities $q_i=\omega_i^s$ and stop at the
same threshold. Write $n_i$ for the counts,
$\lambda_i=-\log\omega_i$, and $N=n_1+n_2$.
The stopped sum $n_1-q_1N$ has second moment $q_1q_2\E N=O(m)$,
by the martingale square identity and the bound
$N\le m/\min_i\lambda_i+1$. Also
$\lambda_1 n_1+\lambda_2 n_2=m+O(1)$. Together these show
that at least half the stopping mass lies among words with
$n_1=q_1m/(q_1\lambda_1+q_2\lambda_2)+O(\sqrt m)$.
For each such $n_1$ there are $O(1)$ choices of $n_2$. Each
word has stopping mass comparable to $e^{-sm}$, so there are
$\gg e^{sm}$ words among these $O(\sqrt m)$ count pairs. Each
forecast centre hits at most one interval per pair. Choose
$m$ so that $e^{sm}$ is a sufficiently large constant times
$L\sqrt{\log L}$. A fixed fraction of intervals is missed, giving
error $\gg e^{-(1-s)m}\asymp L^{-\beta_4}(\log L)^{-\beta_4/2}$.

If $\log p_1/\log r_1\ne\log p_2/\log r_2$, any intervals
containing the same point have comparable $R_w$ and comparable
$P_wR_w^4$. Their count differences therefore satisfy two
independent linear equations with bounded right-hand sides, from
the logarithms of these products. Both count differences are
bounded. Each point lies in only $O(1)$ intervals, because words
with the same counts have the same product. When the contractions
are powers of a common number, comparable products range over
only $O(1)$ values and the same argument applies. Taking
$e^{sm}\asymp L$ with a sufficiently large constant now gives
the matching lower bound for every $h$.

\emph{The exceptional reset strengths.}
The preceding arguments give matching bounds when the counts or the
contraction product limit how many intervals can overlap. The last
case needs a bound on the reset parameters that permit many overlaps.
It remains to treat the proportional case, where
$p_i=r_i^\kappa$ for the same $\kappa>0$. Put
$\rho=e^{-m/(\kappa+4)}$, so every stopping word has
$R_w\asymp\rho$. Let $D\in(0,1)$ solve $r_1^D+r_2^D=1$.
Here $r_1+r_2<1$ because the two images of $I$ are separated
inside $I$. In any interval of length $u\ge\rho$, the number
of stopping words with $b_w$ in that interval is
$O((u/\rho)^D)$. To see this, stop the interval construction
when a contraction product first falls below $u$.
Those prefix intervals have sizes and gaps comparable to $u$,
so only boundedly many can meet the given interval. Under
the Bernoulli weights $r_i^D$ each such prefix has mass
$O(u^D)$, and each of its stopping descendants has mass
comparable to $\rho^D$. When $u$ is within a fixed factor of
$\rho$, the same bound follows directly from separation of
the stopping words.

Fix a compact interval $J\subset(0,1)$ for $h$. Let $\nu$ be
a finite measure on $J$ that assigns mass $O(u^\alpha)$ to
every interval of length $u$, for some $\alpha>D$. Suppose two
stopping intervals collide for some $h\in J$. Write $z$ for the
longest common prefix, $a=R_{w'}/R_w$, and
$\Delta=|\log a|$. The two products are comparable.
The collision implies
\[
 |1-a+h(b_{w'}-a b_w)|\ll_J c\rho,
 \qquad |b_{w'}-b_w|\ll_J \Delta+c\rho.
\]
On the other hand $|b_{w'}-b_w|\gg R_z$, and $R_z\gg\rho$.
Choosing $c$ sufficiently small gives $\Delta\gg_J R_z$.
In particular the products differ. If $n\in\mathbb Z^2$ is the
count vector of $w'$ minus that of $w$, then $|n|_1$ is bounded
by the sum of the two suffix lengths after $z$. Since
$R_w,R_{w'}\asymp\rho$, this sum is
$O(1+\log(R_z/\rho))$. Thus a collision requires
$\rho/\Delta\le C e^{-\eta |n|_1}$ for some $C,\eta>0$.

For fixed $w$ and $n$, the ratio $a$, hence $\Delta$, is fixed.
There are $O((\Delta/\rho)^D)$ candidates for $w'$ by the interval
count, since $b_{w'}$ must lie within $O(\Delta)$ of $b_w$ and
$\Delta\gg\rho$. For each candidate the first collision
inequality restricts $h$ to an interval of length $O(\rho/\Delta)$,
of $\nu$-mass $O((\rho/\Delta)^\alpha)$.
Indeed, at any point of overlap the coefficient of $h$ has
magnitude comparable to $|1-a|\asymp\Delta$, using the small
choice of $c$. The integral with respect to $\nu$ of the fraction
of stopping words involved in a collision is therefore bounded by
\[
 C\sum_{\substack{n\in\mathbb Z^2,\ \Delta(n)>0\\
                   \rho/\Delta(n)\le C e^{-\eta|n|_1}}}
       \bigl(\rho/\Delta(n)\bigr)^{\alpha-D},
 \qquad \Delta(n)=\left|\sum_i n_i\log r_i\right|.
\]
For a fixed $n$ the contributing $\rho$ form a geometric tail
as $m$ increases. Their sum in this display is
$O(e^{-\eta(\alpha-D)|n|_1})$, regardless of the size of $\Delta(n)$.
Summing in $n$ shows that the integrals over $J$ are summable in
$m$. By Tonelli's theorem the collision fraction tends to zero
for $\nu$-almost every $h$. The remaining intervals are pairwise
disjoint, giving the matching bound at $e^{sm}\asymp L$.
The set where the fraction fails to tend to zero is Borel.
If it had dimension greater than $D$, Frostman's lemma would
give a nonzero measure $\nu$ of the specified kind carried
by that set \cite[Chapter~8]{MattilaGeometry}. This proves the
dimension bound on $J$, and a countable compact cover gives it
on $(0,1)$.
\end{proof}

\subsection{A numerical check for the fixed source}\label{app:fixed-check}
We enumerate the posterior distribution in Theorem~\ref{thm:fixed-hmm}
through age nine and assign the mass of older histories to the
representatives at the cutoff. We minimize squared error on this
finite distribution by dynamic programming. For memory budgets
$8\to16$, $16\to32$, and $32\to64$, the local log-log slopes are
$-4.87$, $-4.94$, and $-4.97$ forward, and $-7.94$, $-8.55$, and
about $-8.8$ backward. A cutoff at age ten gives the same values
at the displayed precision. The calculation uses squared error in
the posterior coordinate, which the proof compares with
whole-future relative entropy.
The accompanying file \texttt{check\_fixed\_hmm.py} reproduces this
finite calculation; it is a numerical check, not part of the proof.

\subsection{Invertible updates and perturbations}\label{app:perturbation}

\subsubsection{The common exponent under time reversal}\label{app:symmetry-proof}
The proof of Theorem~\ref{thm:reversible-power} has three parts.
First, word probabilities and derivatives give an upper bound on the
loss. Second, disjoint posterior sets give a matching lower bound
in that direction. Third, we transfer the logarithmic lower bound to
the other direction, even when its posterior sets overlap.

\paragraph{The weight of a word.}
Work under the hypotheses of Theorem~\ref{thm:reversible-power}.
The source has at least two symbols and positive invertible labelled
matrices $T^a$. For a word $w$ listed most recent first, write
$T_w$ for the product in chronological order, $p_w$ for the
stationary probability of the word in that order, and $F_w$ for
the normalized update of the posterior. The composition $F_w$
has the most recent update on the outside. Set
\[
 R_w=\frac{|\det T_w|}{p_w^2},
 \qquad W_w=p_wR_w^2=\frac{|\det T_w|^2}{p_w^3}.
\]
Choose a compact interval $J\subset(0,1)$ whose interior contains
the stationary prior and every image $F_a([0,1])$. For $y\in J$,
the word probability from $y$ is a positive linear function of
$(y,1-y)$ and is uniformly comparable to $p_w$.
The derivative of the normalized update in the probability
coordinate has absolute value $|\det T_w|$ divided by the square
of that same function. Thus all the derivatives have absolute
values comparable to $R_w$, uniformly in $w$ and $y\in J$.

The log odds $u=\log(y/(1-y))$ give an equivalent metric on $J$.
Each symbol acts by a contraction in this metric: for a matrix
with entries $a,b,c,d>0$ in row order, the derivative in log odds
has absolute value
\[
 \frac{|ad-bc|e^u}{(ae^u+c)(be^u+d)}<1.
\]
The supremum is strictly below one, since the derivative tends to
zero at both ends. Let $K$ be the support of the posterior. It is
the compact set obtained by composing the updates along an infinite
past. It is contained in $J$. Every finite word has positive probability, so each finite
prefix of such a past contributes to the support. In particular
$K=\bigcup_a F_a(K)$.

For a concatenation in either order the probability of the second
block, conditional on the first, is comparable to its stationary
probability. Multiplicativity of the determinant now gives
$W_{uv}\asymp W_uW_v$, with constants independent of both lengths.
For $s\ge0$ put
\[
 Z_j(s)=\sum_{|w|=j} W_w^s,\qquad
 P(s)=\lim_{j\to\infty}\frac{1}{j}\log Z_j(s).
\]
Indeed $\log Z_{j+k}(s)-\log Z_j(s)-\log Z_k(s)$ is bounded by
a constant depending on $s$. Applying subadditivity and
superadditivity after adding or subtracting that constant gives
the limit and $\log Z_j(s)=jP(s)+O_s(1)$.
The word weights are bounded above and below by exponentials
in $j$, with a strictly negative upper rate by contraction.
Thus $P$ is continuous and strictly decreasing. It is positive at
zero, and negative at one because $\sum_{|w|=j}p_w=1$ and $R_w$
decays uniformly. Let $s_*$ be its unique zero.
Normalize the weights $W_w^{s_*}$ on each level and take a
subsequential limit of the prefix marginals. For every prefix $u$,
its limiting probability is comparable to $W_u^{s_*}$, by
$W_{uv}\asymp W_uW_v$ and $Z_j(s_*)\asymp1$.

\paragraph{A memory chosen from word probabilities.}
The observed law is non-i.i.d., so $K$ has positive diameter
and at least one one-symbol probability varies with the posterior.
In either excluded case the conditional law of the next symbol
given the entire past would be constant. The same argument holds
in reverse. Theorem~\ref{thm:whole-future} therefore compares loss
to squared posterior error in each direction. Stop a past at its first
prefix $w$ for which $p_w\operatorname{diam}(F_w(K))^2\le\delta$,
using the log-odds diameter. The derivative estimate makes this
product comparable to $W_w$. Invertibility gives a positive lower
derivative bound for each symbol on $J$, so
$\operatorname{diam} F_a(K)\asymp\operatorname{diam}K>0$.
Together with the word estimates, this bounds the change in stopping
cost above and below when a letter is appended. Thus the stopped
products are comparable to $\delta$.
The limiting prefix measure shows that there are
$\asymp\delta^{-s_*}$ stopping words. One forecast per word
gives squared error $O(\delta^{1-s_*})$. In particular,
$d_L\ll L^{-(1/s_*-1)}$.

The upper bound admits a deterministic update. Prepending the new
symbol can only decrease the stopping product of the old word because
its probability is at most the old marginal probability and the
new map contracts log odds. The new stopping prefix is therefore
available after prepending the symbol to the old prefix.

\paragraph{The lower bound with disjoint posterior sets.}
If the sets $F_a(K)$ are pairwise disjoint, two stopping words
with longest common prefix $z$ have sets separated by $\gg R_z$.
This follows from the first-symbol gaps and the minimum derivative
of $F_z$. Their diameters are $O(R_z)$, so the stopping sets
padded by a sufficiently small constant times their own diameters
are disjoint. A padded set missing all the forecast centres has
word mass at least $p_w$ and contributes $\gg\delta$ to squared
error. Choose $\delta\asymp L^{-1/s_*}$ with the constant small
enough to give at least $2L$ stopping words. Then
$d_L\asymp L^{-(1/s_*-1)}$ in this direction.

\paragraph{Why reversal preserves the word weights.}
Under stationary reversal the symbol matrices become
$\Pi^{-1}(T^a)^{\mathsf T}\Pi$, where $\Pi$ is the diagonal matrix
of stationary hidden probabilities. The probability and determinant
of each word then equal those of the reversed word in the original
source. Both $R_w$ and $W_w$ are preserved in this correspondence,
so the exponent in the upper bound is common to both directions.

\paragraph{Separation of word maps under reversal.}
The separation in~\eqref{eq:word-map-separation} transfers at
the same good lengths to the reversed source and also for any fixed
block alphabet paired with its reversed blocks.

To prove this, let $S=\Pi^{1/2}$ and use an orthonormal basis
whose first vector is $(\sqrt{\pi_1},\sqrt{\pi_2})^{\mathsf T}$.
In this basis the first entry of $S T_w S^{-1}$ is $p_w$,
and the corresponding reversed matrix is its transpose.
Divide by $p_w$ and write the resulting matrix as
$\bigl(\begin{smallmatrix}1&b\\c&d\end{smallmatrix}\bigr)$.
Positivity gives uniform bounds on the entries, since $p_w$
is a positive weighted sum of the original entries. The
absolute determinant $R_w$ has a lower bound exponential in
the word length. The posterior coordinates in this basis are
mass one and a contrast $x$ with $x=0$ at the stationary
prior. On either invariant interval $J$, the denominators of
the projective maps are bounded away from zero by the word
probability comparison. For the reverse map $F(x)=(c+dx)/(1+bx)$,
three evaluations at $-r,0,r$ recover its entries:
\[
 c=F(0),\qquad b=\frac{2c-F(r)-F(-r)}{r(F(r)-F(-r))},
 \qquad d=\frac{(1+br)F(r)-c}{r}.
\]
Choose $r>0$ fixed with these points in the reverse interval.
The derivative comparison gives $|F(r)-F(-r)|\gg R_w$.
If two reverse maps are within $\varepsilon$ in supremum norm,
their entries differ by at most $C^n\varepsilon$ for some
$C>1$. In the forward maps the same estimate holds, with a
fixed factor from their denominators. This proves the transfer.

\paragraph{A lower bound from independent blocks.}
Fix a block length $m$ and a nonempty subset $\mathcal W_m$ of its
words. Suppose its block maps are exponentially separated and have
no common fixed point. Give the blocks positive probabilities $q_w$
summing to one. Write $\nu$ for the posterior law obtained by
composing these blocks independently and set
\[
 \begin{aligned}
 H&=-\sum_w q_w\log q_w, & U&=-\sum_w q_w\log p_w,\\
 V&=-\sum_w q_w\log R_w, &
 \chi&=-\sum_w q_w\int\log|F_w'(x)|\,d\nu(x).
 \end{aligned}
\]
In log odds, all block maps are analytic on the invariant interval
and have $0<|F_w'|<1$. The derivative comparison gives $\chi=V+O(1)$,
uniformly in $m$ and $q$. Rapaport
\cite[Definition~1.1 and Theorem~1.2]{RapaportAnalytic} applies after
an affine rescaling of the interval. Feng--Hu
\cite[Theorem~2.8]{FengHu} gives exact dimensionality, with local
dimension $D=\min\{1,H/\chi\}$. We use the independent law to
choose words; the source law still supplies the mass in the loss.

Fix $m$ and take $0<\epsilon<\min\{D,\chi\}$. The law of large
numbers and the ergodic theorem give a set of codes of positive
auxiliary mass, with a common cutoff, on which the first $n$ blocks
$v$ satisfy
\[
 p_v\ge e^{-n(U+C_0+\epsilon)},\qquad
 q^{\otimes n}(v)\le e^{-n(H-\epsilon)},\qquad
 \operatorname{diam} F_v(J)\le r_n=e^{-n(\chi-\epsilon)}.
\]
Here $C_0$ is the uniform log-cost per join in comparing the source
word probability to the product of its block probabilities. The
diameter estimate follows by multiplying derivatives along the
successive coding tails and using bounded distortion. By restricting
the set of codes, still with positive mass, exact dimensionality
ensures that at their projected points $x$,
$\nu(B(x,r))\le r^{D-\epsilon}$ for all sufficiently small $r$,
with a common cutoff.

For $L$ reconstruction points, each $3r_n$ ball around a point
that meets the good projection is contained in a $6r_n$ ball
around a good point. Choose $n$ so that
$n(\chi-\epsilon)(D-\epsilon)=\log L+O(1)$, with the additive
constant large enough that the $L$ balls remove less than half the
good auxiliary mass. The remaining codes supply distinct prefixes
whose entire image intervals lie at distance at least $2r_n$ from
every reconstruction point. Sum their original probabilities.
The prefix events are disjoint, even if their image intervals
overlap. Their auxiliary probabilities sum to a positive constant,
and each has
$p_v\ge e^{-n(U-H+C_0+2\epsilon)}q^{\otimes n}(v)$.
The squared-error lower bound therefore has order at least
$r_n^2 e^{-n(U-H+C_0+2\epsilon)}$ up to a constant.
Theorem~\ref{thm:whole-future} gives the same bound for loss.
Take $L\to\infty$ and then $\epsilon\to0$ at fixed $m$ to obtain
\begin{equation}\label{eq:block-lower}
 \limsup_{L\to\infty}\frac{-\log d_L}{\log L}
 \le \frac{U-H+C_0+2\chi}{\min\{H,\chi\}}.
\end{equation}

\paragraph{Recovering the pressure exponent.}
We will use~\eqref{eq:block-lower} with
$q_w=W_w^{s_*}/Z'_m$ on selected alphabets $\mathcal W_m$ for
arbitrarily large $m$. Suppose $Z'_m=\sum_{\mathcal W_m}W_w^{s_*}
\asymp1$ and $\sum_{\mathcal W_m}\sup_J |F_w'|=O(1)$.
Then $H=s_*(U+2V)+O(1)\asymp m$.
For $\ell_w=\sup_J|F_w'|$, the entropy inequality
$H+\sum_w q_w\log\ell_w\le\log\sum_w\ell_w$ and
$\chi\ge-\sum_w q_w\log\ell_w$ give $H\le\chi+O(1)$.
Thus~\eqref{eq:block-lower} gives an exponent at most
$1/s_*-1+O(1/m)$. Taking $m\to\infty$ matches the stopping-word
upper bound. The argument uses Rapaport's preprint at the
dimension step. Hochman and Solomyak identified a gap in their
entropy argument \cite{HochmanSolomyak,HochmanSolomyakClarification}.
We do not use that step.

\paragraph{Separation in one direction.}
For the last assertion of Theorem~\ref{thm:reversible-power},
suppose one direction has disjoint sets $F_a(K)$. Word maps
in that direction are exponentially separated. Evaluate two
compositions at any point of $K$. After removing their common
prefix, the outputs are in different first-symbol sets. The
minimum derivative of the common prefix bounds how much the
resulting gap can shrink. Word-map separation thus holds in
both directions by the preceding transfer.

For even $m$ take all words of length $m$ with positive
determinant. If the letters have the same determinant sign
this includes every word. If both signs occur, extend each
$(m-1)$-word by a fixed letter of the sign needed to make the
product positive. The comparison for $W_{uv}$ then proves
$Z'_m\asymp 1$. Because $m$ is even, $(\det T^a)^m>0$ for
every symbol, including when the signs of the determinants differ.
Our alphabet therefore contains every constant word $a^m$.
The block maps have no common fixed point in either direction:
$F_a^m$ and the contraction $F_a$ have the same unique fixed
point. A common fixed point of all $F_a$ would give a singleton
posterior support. To bound the sum of derivatives, work first
in the separated direction. In log odds, take a
sufficiently small open neighborhood of $K$ consisting of the
points at distance less than a fixed $\varepsilon$ from $K$.
It contains each of its symbol images by contraction, and
these images are pairwise disjoint by the gaps between $F_a(K)$.
It follows that all length-$m$ images of the neighborhood
are disjoint. Their lengths are comparable to $R_w$ times
its length. Thus $\sum_{|w|=m}R_w=O(1)$, also in the other
direction since reversal preserves the multiset of $R_w$.
The sum of the Lipschitz constants of the selected maps is
bounded by the derivative comparison. Every hypothesis of the block criterion
has now been checked, so it gives the logarithmic exponent in both
directions. This completes the proof of Theorem~\ref{thm:reversible-power}.

\paragraph{Proof of Proposition~\ref{prop:fixed-budget-continuity}.}\label{app:continuity-proof}
Nearby positive models share a compact interval $J$ and a uniform
contraction factor $\theta<1$ in log odds, even at rank-one symbols.
Approximation by finite pasts therefore gives weak continuity of
the posterior law. By the KL chain rule the $j$th term of the
future loss is $O(\theta^{2j})$ uniformly on $J$ because the
updated posteriors differ by $O(\theta^j)$ and all symbol
probabilities are bounded below. Thus the whole-future loss is
continuous jointly in the model and its two starting posteriors.
Centres may be chosen as conditional means in $J$. For $L$
centres the integral of the minimum loss is jointly continuous
by uniform continuity and weak convergence, and minimizing over
$J^L$ proves continuity of $d_L$.

\subsubsection{Separated sources near the fixed example}\label{app:nearby-proof}
To prove Theorem~\ref{thm:perturbation}, we construct nearby sources
with disjoint posterior sets in both directions and evaluate their
limiting exponent. Use the orthonormal basis
$e_0=(1,1)/\sqrt2$, $e_1=(1,-1)/\sqrt2$ for mass and contrast.
With $\sigma=\pm1$ let
\[
 A_\sigma=\tfrac14\begin{pmatrix}1&\sigma/4\\
                       \sigma a&1/4\end{pmatrix},
 \qquad
 B_\sigma=\tfrac14\begin{pmatrix}1&\sigma b\\
                       \sigma h& bh+\eta\end{pmatrix}.
\]
Take $a,b>0$ small, $h$ close to $1/2$, and $\eta\ge0$ small.
The four original-basis matrices are strictly positive by
continuity, and their sum is doubly stochastic since its
mass--contrast form is diagonal with first entry one.
The determinants of the $A$ labels are $(1/4-a/4)/16$, and
the determinants of the $B$ labels are $\eta/16$. When
$a,b,\eta\to0$ and $h\to1/2$ the matrices converge to those
of Theorem~\ref{thm:fixed-hmm}.

First take $\eta=0$. In the forward contrast interval
$[-2/3,2/3]$, the two $A$ maps have separated images of opposite
sign and bounded away from zero. Both $B$ maps are constant,
with distinct outputs $\pm b$ in between. In reverse the $B$
maps are constant with outputs $\pm h$. The reversed $A$ maps
are
\[
 G_\sigma(x)=\frac{\sigma a+x/4}{1+\sigma x/4}.
\]
They contract on $[-2/3,2/3]$ with Lipschitz constants below
$1/2$, and their images lie between the two $B$ values.
On the smaller interval $[-2a,2a]$ they have disjoint images
of opposite sign and map the interval into itself.
Let $C$ be the compact set of limits of compositions using only
the two $G$ maps. It has Lebesgue measure zero because their
Lipschitz constants sum to less than one.

The full reverse posterior support consists of $C$ and the
points $G_w(\sigma h)$ with $w$ a finite word of $A$ symbols,
including the empty word. This set is compact because the
distance of $G_w(\sigma h)$ to $C$ tends to zero uniformly as
$|w|\to\infty$. The two $G$ images of $C$ are disjoint.
For all but a null set of $h$ in any sufficiently small interval
about $1/2$, the two $G$ images of the full support are also
disjoint. To prove this, compare finite words with different
first symbols. If their arguments are both $h$, or both $-h$,
their rational functions are different: at argument zero they
lie in opposite images of $[-2a,2a]$. If the arguments have
opposite signs, the functions have opposite strict monotonicity
in $h$. In either case their coincidence set is finite.
A point from a finite word meets the opposite image of $C$ on
a null set of $h$, since the map from $h$ is smooth with
nonzero derivative on the interval. There are countably many
of these tests. This excludes all possible intersections,
while the two $B$ values are separated from each other and
from both $G$ images.

For such an $h$ every pair of different first-symbol sets has
a positive gap, by compactness. The updates in both directions
remain uniform contractions on the displayed larger intervals
for sufficiently small changes in the matrices. The compact
posterior sets and their first-symbol images vary continuously:
if a list of contractions with common constant $\theta<1$
changes by at most $\varepsilon$ uniformly, its coding limits
change by at most $\varepsilon/(1-\theta)$. Therefore the
separation persists when $\eta>0$ is sufficiently small, and
on an open neighborhood of each resulting positive invertible
model. In a general nearby model the stationary law and
reversed matrices also vary continuously by strict positivity.
One-symbol observability holds in both directions since a
forward $B$ probability and a reverse $A$ probability vary
with the contrast. This property, too, persists under small
changes. Theorem~\ref{thm:reversible-power} now gives a common exponent and
the upper bounds with deterministic memory updates.

For an explicit example, take $a=b=1/100$, $h=1/2$ and
$\eta=1/1000$. Starting with $[-2/3,2/3]$, form the unions of
images after each of up to four symbols. Comparing intervals
with different most recent symbols gives a forward gap of
$9/500$ at depth one and a reverse gap of
$5652184/90012033755$ at depth four. These comparisons use only
the rational endpoints, and the unions contain the posterior
sets. Taking $b=0$ with the other parameters fixed gives an
example separated in reverse only. The depth-four reverse gap
is then $2296297/36489726552$, and both forward reset maps fix
$0$, so their posterior images meet there.

To see the limiting exponent, in the forward direction the
conditional probability of $A_\sigma$ is
$(1+\sigma a x)/4$. The single-letter factors
$|\det A_\sigma|^2/\Pr(A_\sigma\mid x)^3$ are bounded between
$u_-$ and $u_+$, both tending to $1/64$. For either $B$ the
factor is at most $c\eta^2$, since the symbol probabilities
stay bounded below. The chain rule factors $W_w$ into these
single-letter quantities along the successive posterior updates.
Hence for each fixed $s>0$,
\[
 \log(2u_-^s)\le P(s)
      \le\log\bigl(2u_+^s+2(c\eta^2)^s\bigr).
\]
The lower bound counts $A$-only words. Both bounds tend to
$(1-6s)\log 2$, so $s_*\to1/6$ and the common loss exponent
tends to $5$. This proves Theorem~\ref{thm:perturbation}.

\subsubsection{Changing only the reset matrices}\label{app:fixed-reset-proof}
We keep the continuation matrices fixed throughout this subsection.
First we bound the reverse exponent for every reset parameter.
We then prove the common-exponent statement of
Proposition~\ref{prop:reset-only} by checking the block criterion from
Appendix~\ref{app:symmetry-proof}. Finally we evaluate the change in
the exponent as the reset error tends to zero.

\paragraph{A reverse lower bound for every parameter.}
Take $a=b=0$, $h=1/2$ and $0<\eta\le1/32$ in the same matrices.
Put $r=1/4$. A reverse block consisting of $B_+$ followed
by $k$ continuations acts by
\[
 x\longmapsto G_w(x)=\frac{r^k(h+\eta x)}{1+(h+\eta x)b_w},
 \qquad |b_w|\le1/3,
\]
where $b_w$ is the signed sum from the proof of
Theorem~\ref{thm:reset-rates}. Its conditional probability is
$4^{-(k+1)}(1+(h+\eta x)b_w)\ge (3/4)4^{-(k+1)}$.
Each block sends $[-1,1]$ into $J_k=[-r^k,r^k]$.
The $2^k$ centres $G_w(0)$ have gaps at least
$(12/49)r^{2k}$. Indeed the first differing sign in the sum
$b_w$ dominates the tail and gives a gap of at least
$(4/3)r^k$, and $b\mapsto r^kh/(1+hb)$ has derivative of
magnitude at least $(9/49)r^k$. The displacement on $J_k$ is at
most $(3/2)\eta r^{2k}$ and the derivative there is at least
$\eta r^k/2$. Thus the block images are separated on $J_k$.

Condition on a fixed block to enter $J_k$, then take $n$
blocks from the $2^k$ choices. As in the stopping-set lower bound,
the $2^{kn}$ sets have gaps at least a constant depending on $k,\eta$
times $(\eta r^k/2)^n$. Each has word mass at least a fixed
constant times $((3/4)4^{-(k+1)})^n$. Choose $n$ with
$2L\le 2^{kn}<2^{k+1}L$ and count the sets missed by $L$ centres.
This gives
\[
 d_L^\leftarrow\gg_{k,\eta}
 L^{-5-k^{-1}\log_2(64/(3\eta^2))}.
\]
Since $k$ is arbitrary, the upper limit of
$-\log d_L^\leftarrow/\log L$ is at most $5$ for every such
$\eta$. This argument controls the reverse exponent with the
continuation matrices held fixed.

\paragraph{Distinguishing the word maps.}
In contrast coordinates, the forward maps are
\[
 A_\sigma(x)=(x+\sigma)/4,\qquad
 B_\sigma(x)=\frac{\eta x}{1+\sigma x/2}.
\]
In reverse these become $x/(4+\sigma x)$ and
$\sigma/2+\eta x$, respectively. In both directions the four
maps preserve $J=[-2/3,2/3]$ in the contrast coordinate
(equivalently, $[1/6,5/6]$ in probability coordinates).
They have nonzero derivatives and no common fixed point.
The forward reset probabilities and reverse continuation
probabilities vary with $x$. The sums of their Lipschitz
constants on $J$ are at most $1/2+9\eta/2$ forward and
$18/25+2\eta$ in reverse, both less than one.

For rational $\eta$, we first distinguish all finite word maps.
Choose a prime $\ell$ dividing the reduced denominator of $\eta$
and write $v_\ell$ for its valuation on the rationals. On
$J\cap\{v_\ell(x)<0\}$ every forward map keeps the
valuation negative. For an $A$ this follows because adding
$\pm1$ preserves the valuation and dividing by $4$ cannot
increase it. For a $B$ the resulting valuation is $v_\ell(\eta)$
if $\ell$ is odd, and $v_2(\eta)+1<0$ if $\ell=2$ is the
only prime in the denominator. Use an odd prime whenever one
is available. On the real interval $J$, the two $A$ images
are disjoint and both avoid the $B$ images. The two $B$
signs can be distinguished by
\[
 \frac{B_\sigma(x)}{2\eta}
 =\frac{1}{\sigma+2/x}
 \equiv\sigma
 \begin{cases}
 \pmod{\ell},& \ell\text{ odd},\\
 \pmod{4},& \ell=2 .
 \end{cases}
\]
In the second case $v_2(2/x)\ge2$. Start at the rational point
$1/\ell$ in $J$. The output of any nonempty word determines its
outermost symbol. Inverting that map and repeating distinguishes
any two different words of the same length. Transposing the
word matrices, which also reverses their order, gives the same
distinctness in reverse.

For each fixed rational parameter, clear denominators in the four
generators using integer scalar multiples. Word matrices of length
$n$ have entries of size at most $C^n$ for a fixed $C>1$.
Two distinct fractional linear maps differ at one of any three
fixed distinct rational points of $J$, since the numerator of
their difference is a nonzero polynomial of degree at most two.
The rational values at such a point differ by at least $c^n$
for some $c>0$. This gives exponential separation of the maps
in supremum norm, at every length. It also gives separation of
the maps obtained by grouping a fixed number of letters into
one symbol. The grouped families still have no common fixed
point, by using the repetitions of individual letters.

For real parameters, consider blocks of a fixed length $m\ge 2$
that contain both types of letter. We show that no two infinite
codes built from these blocks give the same analytic function
of $\eta$. The forward maps are holomorphic and uniformly
contracting on $|x|\le 3/4$ for $|\eta|<1/10$. Their limits
along an infinite code are therefore analytic on $|\eta|<1/10$.

An initial run of $k$ continuations with signs
$\sigma_1,\ldots,\sigma_k$, listed from outside to inside, sends
the following value $x_B$ to $x_A=(N+x_B)/4^k$, where
$N=\sum_{i=1}^k \sigma_i4^{k-i}$ is odd. A run of $j$
resets applied to a continuation value $x_A$ gives
\begin{equation}\label{eq:reset-germ}
 \frac{2\eta^j}{x_B}
 =\frac{2}{x_A}+\sum_{i=1}^j \sigma_i\eta^{j-i}.
\end{equation}
These formulas show that $x_B$ has coefficients in
$2\eta\mathbb Z_2[[\eta]]$ and $1/x_A$ has coefficients in
$4\mathbb Z_2[[\eta]]$, where $\mathbb Z_2$ is the ring of
$2$-adic integers. Indeed, start with finite codes cut after a
continuation run and take the innermost input to be $0$.
Proceeding outwards, $N+x_B$ has odd constant term, as does
the right side of \eqref{eq:reset-germ}. This proves both
coefficient bounds for the finite codes. Each outer reset
increases the order of agreement of two input series by one,
since $B_\sigma(x)-B_\sigma(y)$ is $\eta(x-y)$ divided by
$(1+\sigma x/2)(1+\sigma y/2)$. Every fixed Taylor coefficient
therefore stabilizes as the cutoff increases, since the code
has infinitely many resets.

The constant term is nonzero precisely for codes starting with
a continuation. For such a code, the reduced denominator $4^k$
and numerator $N$ identify the entire first run: the signs are
unique by the largest differing power of $4$. A code starting
with resets has order of vanishing $j$ by \eqref{eq:reset-germ}.
The coefficients of $2\eta^j/x_B$ modulo $8$ recover all $j$
signs because $2/x_A$ is divisible by $8$ coefficientwise.
Now remove the identified run by injectivity at positive $\eta$.
Repeating shows that the analytic limit identifies the whole code.

Apply \cite[Lemma~2.7 and Theorem~2.10]{SolomyakTakahashi} on
$V=(-3/4,3/4)$ and a compact parameter interval in $(0,1/32]$.
The denominators are at least $5/8$ on $V$. The maps preserve $V$
and their derivatives are uniformly bounded in absolute value by
$\max(1/4,2/25)<1$. The coding argument proves the nondegeneracy
of Definition~2.9 there. Outside a set of Hausdorff dimension zero,
the theorem gives exponential separation at $x=0$ for all sufficiently
long block words with different first blocks. The finitely many shorter
differing suffix pairs have positive supremum distances, since an exact
coincidence would contradict the long-word bound after extension.
A common prefix reduces these distances by at most an exponential
factor, by its minimum derivative. This gives the required all-pairs
separation in supremum norm.

The transfer above gives the same separation in reverse,
since reversing a word preserves the block alphabet. In both directions some block maps have
disjoint images, by choosing the outermost signs of continuations
in forward time and of resets in reverse time. In particular
there is no common fixed point. A countable union over lengths
and compact parameter intervals gives the exceptional set in
the proposition. The restriction to blocks containing both
types of letter follows the use of restricted alphabets in
Solomyak \cite[Section~2]{SolomyakNonlinear}.

We now use this separation of maps to bound the loss from below.
Let $s=s_\eta$ be the common zero of $P$. For a fixed block length
$m\ge2$, let $\mathcal W_m$ consist of all blocks in the rational
case and of the blocks containing both types of letter otherwise.
In either case $Z'_m=\sum_{w\in\mathcal W_m} W_w^s\asymp1$
as $m\to\infty$. For the restricted case the upper bound follows
from $Z_m(s)\asymp1$. To get the lower bound, append a fixed
two-letter block containing one letter of each type to every
word of length $m-2$ and use $W_{uv}\asymp W_uW_v$.
These blocks have total Lipschitz constant at most one, since the
sum of the individual Lipschitz constants is less than one in
each direction. They have exponentially separated word maps
in both directions. The block criterion from the proof of
Theorem~\ref{thm:reversible-power} now applies in each direction.

\paragraph{The change in the common exponent.}
For a continuous function $f$ on $J$, let
$Mf(x)=(f(A_+(x))+f(A_-(x)))/2$, and let $\nu_0$ be the
stationary law of these two affine maps used with equal
probabilities. For $s$ close to $1/6$, set
$\lambda_0=2\cdot64^{-s}$, $\delta=(\eta^2/4)^s$, and
\[
 g_s(x)=\sum_{\sigma=\pm1}(1+\sigma x/2)^{-3s},
 \qquad Qf(x)=\sum_{\sigma=\pm1}
                 (1+\sigma x/2)^{-3s} f(B_\sigma(x)).
\]
The operator $\mathcal T=\lambda_0M+\delta Q$ satisfies
$Z_n(s)=(\mathcal T^n1)(0)$ in the forward direction. This
follows by the chain rule for word probabilities: the
single-letter factors of $W$ are $1/64$ for an $A$ and
$(\eta^2/4)(1+\sigma x/2)^{-3}$ for a $B$.
At $s=1/6$ the contribution from the two continuations is one,
and $\mathcal T1$ exceeds one uniformly on $J$. By iteration
$P(1/6)>0$, so $s_\eta>1/6$ for every $\eta$ in the interval.

For a Lipschitz function, $M^k f$ tends uniformly to $\nu_0(f)$
with error $O(4^{-k})$ times its Lipschitz constant, by coupling
two initial points under the same affine maps. Therefore
\[
 u=\lambda_0^{-1}\sum_{k\ge0}M^k(g_s-\nu_0(g_s))
\]
is uniformly bounded for $s$ near $1/6$. With $f=1+\delta u$
we have $\mathcal T f=(\lambda_0+\delta\nu_0(g_s))f+O(\delta^2)$
uniformly. Indeed the terms linear in $\delta$ cancel by the
defining series for $u$. For small $\eta$, $f$ is bounded
above and away from zero. Positivity of $\mathcal T$ lets
us iterate the resulting upper and lower inequalities for
$\mathcal T f/f$. Thus
\[
 e^{P(s)}=\lambda_0+\delta\nu_0(g_s)+O(\delta^2).
\]
It follows that $s_\eta\to1/6$. At the root the same estimate gives
$s_\eta-1/6=O(\eta^{1/3})$, so
$(\eta^2/4)^{s_\eta}\sim 4^{-1/6}\eta^{1/3}$.
Expanding $\lambda_0$ and $1/s_\eta-1$ at $s=1/6$ proves the
claimed coefficient formula. The measure $\nu_0$ is the law
of $\sum_{j\ge1}\varepsilon_j4^{-j}$ with independent fair signs.

\subsection{Prediction as the reset error decreases and the memory grows}\label{app:post-reset}

\subsubsection{When the original rates persist}\label{app:budget-proof}
The estimates in this subsection are uniform in the reset error and
the memory budget. For Theorem~\ref{thm:reset-window}, one reset and
the following run give the first lower bounds. A memory that stores
a shortened account of earlier runs gives the upper bounds. Two
successive runs give the additional reverse lower bound.

In either time direction, let $D_L$ be the least expected squared
error in approximating the posterior hidden-sign mean $x$ by $L$
centres. Uniformly in $\eta$, $d_L\asymp D_L$. Indeed, the
posteriors lie in $[-2/3,2/3]$, so data processing bounds the
future log loss above by a constant times squared error. The
probability of $B_+$ forward, or $A_+$ backward, is affine in $x$
with a fixed nonzero slope, giving the lower bound by Pinsker's
inequality. Conditional means give the optimal forecasts on cells.

Group histories by their last reset $B_\sigma$ and the following
$k$ continuations $w$. Such a reset exists almost surely since
the conditional probability of a continuation is $1/2$. Put
$r=1/4$ and $h=1/2$. If $x$ is the posterior just before this
block, the final posterior $H_{\sigma,w}(x)$ is, respectively,
\[
 b_w+r^k\frac{\eta x}{1+\sigma hx},\qquad
 r^k\frac{\sigma h+\eta x}{1+(\sigma h+\eta x)b_w}.
\]
In each formula the $b_w$ run over the signed base-four sums
$\sum_{j=1}^k\epsilon_j4^{-j}$ (the word order is reversed between
the formulas). They lie in $[-1/3,1/3]$ and distinct values are
at least a constant times $r^k$ apart. Conditional on $x$, the
block has probability $4^{-(k+1)}$ times $1+\sigma hx$ forward,
or $1+(\sigma h+\eta x)b_w$ backward, by multiplying its matrices.
Both factors are bounded above and below. The stationary mean of
$x$ before the block is zero. Hence its marginal probability is
exactly the same as at $\eta=0$ in either direction. This is used
only for a suffix beginning with a reset. In both formulas
$|H'_{\sigma,w}|\ll\eta r^k$, and $H_{\sigma,w}(0)$ is the
unperturbed value.

For a lower bound, fix the initial $x$, the sign $+$ and
$2L\le2^k<4L$. As $w$ varies the outputs are separated by
$\gg r^k$ forward and $\gg r^{2k}$ backward. The second estimate
follows by differentiating in $b_w$, since $h+\eta x$ is bounded
away from zero. At least half the outputs miss the $L$ centres
by a fixed fraction of this spacing. Multiplying the squared
spacing by their total probability $\gg 2^{-k}$ and integrating
over stationary $x$ gives $D_L\gg L^{-5}$ and $D_L\gg L^{-9}$.

\emph{Allocating centres across reset ages.}
Write $b=5$ forward and $b=9$ backward. Theorem~\ref{thm:fixed-hmm}
and the quadratic comparison supply $L/3$ centres (rounded down)
for the exact-reset values $H_{\sigma,w}(0)$ with mean squared
error $O(L^{-b})$. For large $L$ use these on the tail
$k\ge K_L=\lfloor\log_2(cL)\rfloor$ with $c>0$ small.
For $k<K_L$ store $(\sigma,w)$ and an estimate of the posterior
just before the reset chosen from $m_k(L)<L$ centres.
Choose $\sum_{k<K_L}2^{k+1}m_k(L)\le2L/3$ as detailed below.
Small budgets use the one-state estimate zero. Clip estimates to $[-2/3,2/3]$.

For $k<K_L$
decode as $H_{\sigma,w}$ applied to the earlier state's estimate.
For $k\ge K_L$ use the exact-reset centres. The latter
contribution is $O(L^{-b}+\eta^2L^{-5})$ by the common suffix
probabilities, $|H'_{\sigma,w}|\ll\eta r^k$ and
$\sum_{k\ge K_L}2^{-k}r^{2k}\ll L^{-5}$. For each shorter
suffix the block probability given the entire earlier past is
$O(4^{-k})$. Integrating the squared earlier error against its
stationary law and summing over the signs and words gives
\[
 D_L\le C(L^{-b}+\eta^2 L^{-5})
       +C\eta^2\sum_{k<K_L}2^{-5k}D_{m_k(L)}.
\]
Using the future law started from the decoded mean gives excess
log loss at most a constant times $D_L$, by the mixture bound above.
In reverse, induct on $L$ with $D_m\le Bm^{-9}$ for $m<L$ and
take $m_k=\lceil(L/2^k)^{3/5}\rceil$. The choices in both directions
give $m_k<L$ for large $L$, and bounded budgets are covered by
increasing $B$.
The number of states allocated to the shorter words is $O((c+c^{2/5})L)$.
The weighted sum of their errors is at
most $B L^{-27/5}\sum_{k<K_L}2^{2k/5}\ll B L^{-5}$.
Choose $\eta L^2$ smaller than a fixed constant so that the term
containing $B$ is at most $B L^{-9}/2$. This proves the claim
there. For $L\sqrt\eta\le M$, run the encoder at a smaller
budget equal to a fixed fraction of $L$ depending on $M$.
Forward, allow a small change in the exponent to obtain a bound
uniform in $\eta$. Put $u=5-D\eta^{1/3}$ with a large absolute
constant $D$, and first take $\eta$ small enough that $4\le u<5$.
Set $\gamma=6/(1+u)$, $t=1-2^{1-\gamma}$, and
$m_k=\lceil Lt\,2^{-\gamma k}/8\rceil$. Summing the geometric
series shows that these allocations use at most $L/4+2cL$ states.
Since $5-u\gamma=\gamma-1$, the induction hypothesis
$D_m\le Bm^{-u}$ bounds the sum in the recurrence by
$8^u B L^{-u}t^{-(1+u)}$. Here $t\asymp 5-u$ uniformly for
$4\le u<5$. Thus $\eta^2t^{-(1+u)}\ll
D^{-(1+u)}\eta^{(5-u)/3}$, and choosing $D$ large absorbs the
term containing $B$. We obtain $D_L\ll L^{-5+D\eta^{1/3}}$.
When $\eta^{1/3}\log L\le M$ this is $O_M(L^{-5})$.
For the remaining $\eta$ in this range, $L$ is bounded in terms of
$M$ and the one-state predictor suffices.

The entries and the nonzero one-symbol slopes are bounded away
from zero uniformly for $0\le\eta\le1/32$. Thus
Theorem~\ref{thm:online} applies with one constant in both directions.
Using a fixed fraction of $L$ for the preceding allocation preserves
both rates and their budget ranges.

\emph{The additional cost of two reverse blocks.}
Take two reverse blocks starting with $B_+$, of continuation
lengths $k_1,k_2$. Choose $n=k_1+k_2$ with $2L\le2^n<4L$
and choose $d=k_2-k_1$, of the same parity as $n$, so that
$c_1/16<\eta 4^d\le c_1$ for a small fixed $c_1>0$. Nonnegative lengths
exist for $L\ge C_0/\sqrt\eta$ with $C_0$ absolute. After the
first block the posterior lies within $O(r^{k_1})$ of zero.
For each second word $v$, the final points therefore lie within
$O(\eta r^{k_1+k_2})$ of $H_{+,v}(0)$. These centres have
gaps $\gg r^{2k_2}$, and our choice of $d$ makes the radii less
than one quarter of the gaps. Within each such group the second
map has derivative $\gg\eta r^{k_2}$, while the first block's
outputs have gaps $\gg r^{2k_1}$ for fixed initial $x$. Thus
all $2^n$ final points have gaps $\gg\eta r^{k_2+2k_1}$.
Each word pair has conditional probability $\gg4^{-n}$.
Counting the missed points as before gives
\[
 D_L\gg 2^{-n}\eta^2 r^{2(k_2+2k_1)}
       =\eta^2 2^{-7n}4^d\asymp\eta L^{-7}.
\]
For smaller $L$, the earlier $L^{-9}$ lower bound absorbs this
term. This proves Theorem~\ref{thm:reset-window}.

\subsubsection{The reverse rate beyond the threshold}\label{app:beyond-proof}
We next prove Theorem~\ref{thm:post-reset}. The upper bound allocates
memory among recent runs, keeping only the digits that can affect the
forecast at the required precision. For the lower bound, we count
separated forecasts after two runs. Write $r=1/4$, $h=1/2$,
$H=\log_4(1/\eta)$ and $N=\log_2 L$. In reverse, a reset of sign
$\sigma$ followed by $k$ continuations with signed sum $b_w$ sends
the earlier mean $x$ to
\[
 r^k\frac{\sigma h+\eta x}{1+(\sigma h+\eta x)b_w}.
\]
On the posterior interval the derivatives with respect to $x$ and
$b_w$ are $O(\eta r^k)$ and $O(r^k)$, respectively. The same
bounds apply if only an initial segment of the digits of $b_w$ is used.
As in Theorem~\ref{thm:reset-window}, squared error in the mean
and whole-future prediction loss have the same order.

\paragraph{How many digits to keep.}
Take an integer $H\le n\le4H$ and put $F=(19n+8H)/3$. We construct
a memory with at most $2^n$ times a polynomial in $n$ states and
squared error at most $2^{-F}$ times a polynomial in $n$.
Use the seven most recent resets, numbered from newest to oldest.
Record their signs and the number $k_i$ of continuations following
each, with every count stopped at $K=\lceil F\rceil+1$. Define
\[
 S_i=\sum_{l=1}^i k_l,\qquad
 W=\sum_{l=1}^7\min(k_l,\lfloor4H\rfloor),\qquad v=(F-W)/4 .
\]
For word $i$ keep its first $q_i$ chronological digits, where
\[
 q_i=\min\{k_i,\max(0,\lceil v-S_i-(i-1)H\rceil)\}.
\]
Starting another continuation can increase the length needed for
the newest word only if it was kept in full, in which case the new
digit is available. The other lengths can only decrease. At a reset,
discard the oldest word. This can increase $v$ by at most $H$, and
each surviving word moves one place farther from the present, adding
$H$ to its subtraction in the formula for $q_i$. Thus every update
can be made from the current state and the new symbol. The seven
resets exist almost surely in a stationary past. For a finite
input stream the same rule applies after its seventh reset.

To count states, put $s_i=\sum_{l\le i}q_l$ and $s_0=0$.
If $s_7\ge n$, then $W\ge n$. Indeed the ages sum to at least
$s_7$, and shortening even one contributes $\lfloor4H\rfloor\ge n$.
Hence $v\le v_0=(4n+2H)/3$. Whenever $q_i>0$, using
$S_i\ge s_i$ gives
\[
 2s_i\le s_{i-1}+v_0-(i-1)H+1.
\]
Otherwise $s_i=s_{i-1}$. Now $s_1\le v_0/2+1\le n+1$ and
$s_2\le n+2$ since $3v_0/4-H/2=n$. For $i\ge3$ we have
$v_0-2H\le n$. It follows that $s_7\le n+O(1)$ in every case.
There are at most $2^7(K+1)^7$ choices of signs and ages.

If any age reaches $K$, use zero as the posterior mean. This costs $O(2^{-K})$
in expectation, since each symbol independently has reset type with
probability $1/2$. Otherwise apply the seven block maps in time order,
starting from zero and using the stored digits. The initial error
contributes at most $C\eta^7 r^{S_7}\le C r^v$, since $F\le28H$.
A word with $q_i=k_i$ adds no error. Any other word contributes at
most $C\eta^{i-1} r^{S_i+q_i}\le C r^v$ by the derivative bounds.
Each unsaturated age pattern has probability at most $2^{-W}$, so
its contribution to squared error is $O(2^{-W}r^{2v})=O(2^{-F})$.
Summation gives the claimed polynomial factor. Its logarithm is only of logarithmic size in the number of retained
digits, so it disappears from the exponent limit.
For fixed $1/2<A\le2$, take $n=\lfloor N-C_0\log_2(N+2)\rfloor$
with $C_0$ large. For small $\eta$ this lies in $[H,4H]$ and the
memory fits within $L$ states. Thus its loss is at most
$2^{-(19N+8H)/3+O(\log N)}$.

\paragraph{Which pairs of words remain distinguishable.}
Let $C_j$ be the set of $j$-digit signed base-four sums and
$C_\infty$ the corresponding infinite Cantor set. We need one
fact about the finite sets. If $f(x)=-\kappa/[h^2(x+\lambda)]$,
with $1\le\kappa\le4$ and $3/2\le\lambda\le5/2$, then for
every $\epsilon>0$ the set $C_j+f(C_j)$ contains at least
$c_\epsilon 4^{(1-\epsilon)j}$ points at pairwise distances
$\ge c_\epsilon r^j$, uniformly in the two parameters.

To see this, consider first the linear sums $C_\infty+sC_\infty$.
They are generated by the four maps $z\mapsto(z+a+sb)/4$,
$a,b\in\{-1,1\}$. No two different infinite addresses give values
identical as functions of $s$, since signed base-four digits have
unique addresses in each coordinate. Hochman's parameter theorem
\cite[Theorems~1.7--1.8]{HochmanOverlaps} gives Hausdorff dimension
one for the sum outside a set of slopes of dimension zero on each
compact interval. On the hull of $C_\infty$,
$7/6\le x+\lambda\le17/6$, so $|f''|$ is bounded above and away
from zero uniformly in the parameter rectangle. Thus $f'$ is
bi-Lipschitz there and $f'(C_\infty)$ has dimension $1/2$.
Choose $x_0\in C_\infty$ with a nonexceptional slope $s=f'(x_0)$.
We now pass from that linear sum to the nonlinear finite sums.

For any sufficiently large fixed $D$, choose a length $m$ and at
least $4^{(1-\epsilon/2)m}$ digit pairs in $C_m^2$ whose linear sums
are $2Dr^m$ apart. Indeed dimension one supplies that many separated
points at scale $4Dr^m$ for large $m$, and truncation moves each
by $O(r^m)$. Fix an initial digit string for $x$ near $x_0$ on
whose entire interval $|f'-s|\le r^m/2$, and fix an equally long
initial string for $y$. After these strings concatenate any of the
chosen $m$-digit pairs repeatedly, filling the last incomplete
block with fixed digits. At the first differing block, rescale by
the common prefix length. The linear sums differ by at least $2Dr^m$
before tails are added. Later digits change the difference by
$O(r^m)$, and replacing $s(x-x')$ by $f(x)-f(x')$ introduces another
$O(r^m)$ in the same coordinates by the mean value theorem.
Choosing $D$ larger than these constants proves separation at
scale $r^j$. The fixed initial and final digits cost only a constant
factor in the count. The strict margins in the gap and derivative
bounds persist near $(\kappa,\lambda)$ by continuity. A finite cover
of the compact parameter rectangle gives common constants and a
common lower threshold for $j$. Reducing $c_\epsilon$ handles
the remaining finite lengths. This proves the finite-sum bound.

\paragraph{The lower bound.}
Fix the posterior $x$ before two consecutive positive resets and
their runs of $j$ and $k=e+2j$ continuations, in that order, where
$e=\lceil H\rceil$. Write $u=h+\eta x$ and split the signed sum
of the second word into its first $e+j$ digits $B$ and its last
$j$ digits $y$, so $b_2=B+r^{e+j}y$. If $z\in C_j$ is the first
word's sum, direct substitution gives the final posterior as
\[
 \frac{r^k}{B+1/h+r^{e+j}(y+f(z))},\qquad
 \kappa=\eta 4^e,\quad \lambda=1/u+\eta r^j/h .
\]
These parameters lie in the rectangle above for every allowed $x$.
The possible $B$ are $\gg r^{e+j}$ apart. Retain a fixed fraction
of them spaced far enough that the different sets of denominators
have gaps $\gg r^{e+j}$, using the uniform bound on $|y+f(z)|$.
Within each retained set use the separated digit pairs just proved.
The denominators are bounded above and away from zero, so inversion
preserves the order of these gaps. Thus there
are at least $c_\epsilon 2^{e+(3-2\epsilon)j}$ final posteriors
with gaps $\gg_\epsilon r^{2k}$. Each selected word pair has
conditional probability $\gg4^{-(e+3j)}$.

Take $j=\lceil(N-e+C_\epsilon)/(3-2\epsilon)\rceil$ with
$0<\epsilon<1/2$ and $C_\epsilon$ large enough to leave at least
$2L$ posteriors. At least $L$ miss every one of $L$ forecast
centres by a fixed fraction of the gap, for each initial $x$.
Integration gives
\[
 d_L^\leftarrow\gg_\epsilon L\,4^{-(e+3j)}r^{4k}
       =2^{N-10e-22j}.
\]
Let $\eta\downarrow0$ at fixed $\epsilon$, then $\epsilon\downarrow0$.
Since $e=H+O(1)$ and $N=2AH+o(1)$, this bounds
$\limsup\log(d_L^\leftarrow)/\log\eta$ by $(19A+4)/3$.
The upper bound attained by the updating memory gives the opposite
inequality for the lower limit. Since this memory is also a summary
of the entire past, the two bounds prove the assertion for both kinds
of memory.

\subsection{The loss exponent with overlapping posteriors}
\label{app:double-overlap}

We prove Theorem~\ref{thm:double-overlap} in the log-odds coordinate on
the compact invariant interval $J$ of Appendix~\ref{app:symmetry-proof}.
There is a uniform symbol contraction $\theta<1$, and
$\inf_J|F_w'|\asymp\sup_J|F_w'|\asymp R_w$. In particular,
$-\log R_w\asymp |w|$ for long words, and $-\log p_w\asymp |w|$
since every symbol has conditional probability bounded away from zero
and one. The non-i.i.d.\ assumption implies that at least one
next-symbol probability varies with the posterior, giving (O) of
Theorem~\ref{thm:whole-future} at length one. That theorem and clipping
the reconstruction points to the posterior interval for the lower
bound make the unrestricted loss $d_L$ comparable to
\[
 E_L=\inf_{\substack{\Gamma\subset J\\|\Gamma|\le L}}
      \int\operatorname{dist}(x,\Gamma)^2\,d\mu(x),
\]
where $\mu$ is the law of the posterior in the chosen direction.
The same quadratic upper bound applies to a predictor whose state
determines an approximation to the current log odds.

\paragraph{Lower bound.}
The correspondence between reversed word matrices preserves $p_w$ and
$R_w$, hence preserves the bins. The separation argument in
Appendix~\ref{app:symmetry-proof} transfers the supremum-distance bound
to the other direction at the same word lengths, with a possibly smaller
exponential base. For each fixed block length $m$, it also gives
exponential separation of the block maps. Indeed, at a good length
$n=km+r$ with $0\le r<m$, compose any two distinct length-$km$ word maps
on the outside with the same $r$-symbol word. The resulting maps are at
least $c^n$ apart, and the outer map is Lipschitz with constant at most
one. The length-$k$ block words are thus separated at exponentially
small scale along an unbounded sequence of $k$.

For a bin with coordinates $(u,t)$ and $h=\log|\mathcal C|>0$, let $q$
be its uniform law mixed with weight $e^{-m}$ of the uniform law on
all length-$m$ words. Its full support includes each repeated letter
$a^m$. The contractions $F_a^m$ and $F_a$ have the same fixed point.
If all those fixed points agreed, the stationary posterior would be
constant and the observed sequence would be i.i.d. The independent
block law thus meets the hypotheses for~\eqref{eq:block-lower}.
Its entropy $H$ differs from $h$ by $O(me^{-m})$, by conditioning on the
mixing coin. Its mean source cost $U$ is $u+O(1)$, and its mean
logarithmic contraction $\chi$ is $t+O(1)$, by uniform derivative
comparison. The constants in these estimates are independent of the
bin and of $m$.

Each bin obeys $h-u\le1$, since its words have probability greater
than $e^{-u-1}$ and their probabilities sum to at most one. There are
$O(m^2)$ bins, so some bin has $h\ge m\log|\mathcal A|-O(\log m)$.
Consequently the minimum defining the exponent is bounded above
uniformly in $m$. In a minimizing bin $\min(h,t)\gg m$, since the
numerator is at least $2t-1$ and $t\asymp m$. Apply
\eqref{eq:block-lower} first at fixed $m$ and then along minimizing
bins realizing the limit inferior. It gives
\[
 \limsup_{L\to\infty}\frac{-\log d_L}{\log L}
 \le \liminf_{m\to\infty}
      \min_{\mathcal C:\,h>0}\frac{u+2t-h}{\min(h,t)}=\beta_{\mathrm{ov}}.
\]
The same bound holds for the recursively updated class, whose infimal
loss is at least $d_L$. Since $\min(h,t)\le t$ and $t\asymp m$,
the same bin estimates give $2\le\beta_{\mathrm{ov}}<\infty$.

\paragraph{Upper bound.}
Use half-open dyadic cells, including the right endpoint in the last cell.
At scale $r=2^{-j}$, stop a past at its first prefix $w$
with $\sup_J|F_w'|\le r$. Appending an older letter composes on the
inside. The new supremum is at most $\theta$ times the old one,
and at least a fixed positive proportion of the old
supremum by bounded distortion and the minimum symbol derivative.
Thus the stopped words have $t=-\log r+O(1)$ and lengths $m\asymp j$.
Their cylinder events partition the past and their posterior images
have diameter at most $r|J|$.

Partition the stopped events by $(m,u,t)$, using $h$ from the full
length-$m$ bin. Each group has mass at most $e^{h-u}$ and meets at most
$O(e^{\min(h,t)})$ dyadic cells of length $r|J|$. Here each word meets
a bounded number of cells and there are $O(e^t)$ cells in $J$.
For $q\in(1/(1+\beta_{\mathrm{ov}}),1)$, concavity across cells bounds the sum of the
$q$th powers of their group masses, times $(r|J|)^{2q}$, by a fixed
multiple of
\[
 \exp\bigl((1-q)\min(h,t)+q(h-u-2t)\bigr).
\]
Subadditivity of the $q$th power allows summation over the groups.
If $\min(h,t)\le\gamma t$ for sufficiently small fixed $\gamma>0$,
then $h-u\le1$ makes the exponent at most $-qt+q$.
For the remaining groups the bin ratio is at least $\beta_{\mathrm{ov}}-\epsilon$
once $j$ is large. With $\epsilon>0$ small, the exponent is at most
$[1-q-q(\beta_{\mathrm{ov}}-\epsilon)]\min(h,t)$, a negative multiple of $j$.
There are polynomially many groups at each scale. It follows that
\[
 S_q=\sum_{I\ {\rm dyadic\ in}\ J}(\mu(I)|I|^2)^q<\infty.
\]

Split a dyadic cell whenever $\mu(I)|I|^2>\delta$. The finite tree
has at most $S_q\delta^{-q}$ internal nodes, so it has at most
$1+S_q\delta^{-q}$ leaves. A midpoint in each leaf gives squared
error at most $S_q\delta^{1-q}$. Taking $\delta$ of order $L^{-1/q}$
with the number of leaves at most $L$ gives
$E_L=O_q(L^{-(1-q)/q})$. Letting $q$ decrease to $1/(1+\beta_{\mathrm{ov}})$ proves
$E_L=L^{-\beta_{\mathrm{ov}}+o(1)}$ together with the lower bound.

Theorem~\ref{thm:online} now gives the same exponent with
deterministic symbol updates. Multiplying the state budget by its
fixed constant does not change the logarithmic limit.

\paragraph{Algebraic matrices.}
If the entries lie in a fixed number field, multiply the generators
by a common integer so that their entries are algebraic integers;
the maps are unchanged. At least one of three fixed rational points
in the posterior probability interval distinguishes two distinct
fractional-linear maps. Clear the fixed evaluation denominators.
The numerator of a nonzero difference of map values is then an
algebraic integer whose conjugates all have size at most $\exp(O(n))$
for word length $n$. Its nonzero norm gives a lower bound
$\exp(-O(n))$ at the real embedding. The real denominators are at
most $\exp(O(n))$ as well. Thus absence of exact coincidences at
equal lengths implies exponential separation. Passing to log odds
changes distances only by fixed factors on the compact intervals.

\paragraph{A nonreversible example with overlap in both directions.}
\label{app:overlap-example}
Use three symbol matrices $A/1446$, $B/1446$, and $C/1446$, where
\[
 A=\begin{pmatrix}722&9\\2&690\end{pmatrix},\qquad
 B=\begin{pmatrix}683&9\\9&722\end{pmatrix},\qquad
 C=\begin{pmatrix}15&8\\8&15\end{pmatrix}.
\]
Their sum is stochastic after normalization. The stationary row is
$\pi=(19,26)/45$, and
\[
 p(ABC)-p(CBA)=\frac{2184\cdot41}{45\cdot1446^3}>0.
\]
The observed process is therefore nonreversible and non-i.i.d.

Write $F_M$ for the posterior map of a matrix $M$ in the probability
coordinate. The maps are increasing. Direct substitution bounds the
fixed points of $F_B,F_A,F_{A^{\mathsf T}}$ in $(1/10,1/5)$,
$(3/4,4/5)$, and $(9/10,19/20)$, respectively. The fixed point of
$F_C$ is $1/2$. The interval between the extreme fixed points is
invariant. The images under the two extreme maps cover it with strict
overlap, since
\[
 F_B(3/4)=2058/2807>1/2,\qquad
 F_A(1/5)=730/3499<1/2,\qquad
 F_{A^{\mathsf T}}(1/5)=758/3520<1/2 .
\]
Contractivity in log odds makes this interval the unique invariant
compact set, hence the posterior support. This applies to the forward
and transposed generators. The common diagonal change of coordinates
from transposition to time reversal preserves the overlap.

Modulo $7$, the generators are rank-one matrices $uu^{\mathsf T}$
with respective $u=(1,2)^{\mathsf T},(2,1)^{\mathsf T},(1,1)^{\mathsf T}$.
Every inner product of two such vectors, including repetitions, is
nonzero modulo $7$. Each word product is thus nonzero modulo $7$, and
its row space determines its last letter. Proportional integer
products must have a rational proportionality factor with $7$-adic
valuation zero, since each product has an entry not divisible by
$7$. Their last letters agree and can be cancelled, because the
generators are invertible. Induction distinguishes all equal-length
words as projective maps. Two distinct rational fractional-linear maps
differ at one of any three fixed rational points in the filter interval.
The word matrix entries, and the resulting evaluation denominators,
grow at most exponentially in word length, giving the required
exponential separation.

We now compute the exponent in Example~\ref{ex:double-overlap}. To see this, use
$q_w=p_w$ in~\eqref{eq:block-lower}, so $U=H$. The sum of the
conditional probabilities of $A$ and $B$ is $1423/1446$, and each
is at most $731/1446$. Their probability-coordinate derivatives are
greater than $9/10$, and $F_C'=7/23$. Since $R_w$ is the derivative
at the stationary prior,
\[
 \frac Hm\ge\frac{1423}{1446}\log(1446/731)>\frac{39}{100},
 \qquad
 \frac Vm\le\log(10/9)+\frac{23}{1446}\log(23/7)<\frac{3}{20}.
\]
Here $V=-\sum_w p_w\log R_w$. As $\chi=V+O(1)$, the converse gives an exponent at most $2$.
An equally spaced scalar quantizer gives exponent at least $2$,
and the online conclusion follows from
Theorem~\ref{thm:double-overlap}. In this same example the exponent
$1/s_*-1$ from the original pressure is strictly less than $2$.
Indeed, on words containing only $A$ and $B$, each step has
conditional probability at least $692/1446$ and derivative at least
$9/10$, so
\[
 P(1/3)\ \ge\ \log 2+
 \tfrac13\log\!\left((692/1446)(9/10)^2\right)>0 .
\]

\subsection{Updating a summary at the same loss}\label{app:online}

\begin{proof}[Proof of Theorem~\ref{thm:online}]
Let $P$ denote orthogonal projection onto the observable space $V$
of Section~\ref{sec:hidden}. Work on the compact set
$K=P\{y\in\Delta_G:y_g\ge\tau\}$, with the Euclidean metric.
If $K$ is a singleton the assertion is immediate. Write $x_t=PY_t$.
The projected update $F_w(Py)=P(yT^w/(yT^w\mathbf1))$ is well defined
because $T^w V\subset V$, and maps $K$ into $K$. For a codebook
$\Gamma$ of $L$ points in $K$, put
$E(\Gamma)=\E\operatorname{dist}(x_t,\Gamma)^2$.
By compactness a minimizing codebook exists. The projected lower
bound in Section~\ref{sec:hidden}, applied to conditional means
given an arbitrary summary, gives $\min E(\Gamma)\le C_1d_L$.
Conversely a decoded point of $K$ can be lifted to a row with
entries at least $\tau$, with loss at most $C_2$ times squared
projected error.

\emph{Contraction.} There are $A\ge1$ and $0<\theta<1$ with
$\operatorname{Lip}(F_w)\le A\theta^{|w|}$. Indeed, writing
$h=T^w\mathbf1$ and $R_i=e_iT^w/h_i$, the diameter of the rows $R_i$
in $\ell^1$ is at most $2(1-\tau^2)^{|w|}$. To see this, condition
each transition on the remaining observed suffix. For letter $a$
and remaining likelihood column $g>0$, the rows are
$T^a_{ij}g_j/(T^ag)_i$. Each dominates $\tau^2$ times the first
row, so their stochastic matrix contracts zero-sum rows by
$1-\tau^2$. The product has rows $R_i$ by cancellation of the
normalizations. For $z=P(y-y')$ and $f=y'T^w/(y'h)$, subtraction gives
\[
 F_w(Py)-F_w(Py')=(yh)^{-1}\sum_i z_i h_i P(R_i-f).
\]
Here $f$ is a convex combination of the rows and $yh\ge\tau\sum_i h_i$.
This proves the assertion with constants uniform under \textup{(P)}.

\emph{Rounding without a clock.} Add to a minimizing codebook the
fixed point $x_a$ of one letter $a$ (a sufficiently high power is
a contraction). Choose $b\ge2$ with
$\lambda=\theta(2A)^{2/b}<1$. Use two distinct letters $a,d$,
the one-letter case being trivial. End a block when it reaches
length $b$ or when the last $b$ symbols spell $da^{b-1}$, whichever
comes first. Keep the centre, the unfinished block and the last
$b-1$ symbols. At a block end apply its map to the stored centre,
round to a nearest centre with fixed tie breaking, and empty the
buffer. A marker $da^{b-1}$ aligns all buffers. Following it by
enough full blocks of $a$ sends every centre to $x_a$, since each
such rounding reduces the distance to $x_a$ by a factor at most
$2A\theta^b<1$ and the codebook is finite. This synchronizing word
occurs arbitrarily far in the past almost surely by positivity.
Its length need not be stored. The resulting state is a stationary
deterministic function of the past.

At a block end $s$ with preceding end $s-l$, the error satisfies
$e_s\le 2A\theta^l e_{s-l}+\operatorname{dist}(x_s,\Gamma)$,
using the original codebook on the right. The marker cannot overlap
itself, so in any interval of $j$ symbols there are at most
$2+2j/b$ ends, counting full blocks and markers separately.
Propagate the centre through the unfinished block to decode.
Iterating the error bound from the remote past therefore bounds
the decoded error at $t$ by
\[
 A(2A)^2\sum_{j\ge0}\lambda^j
                \operatorname{dist}(x_{t-j},\Gamma).
\]
Its $L^2$ norm is at most $C_3\sqrt{d_L}$ by stationarity and
the triangle inequality.

Finally keep this device at time $t-l_0$ and buffer the last $l_0$
symbols, feeding the oldest buffered symbol to the device at each
step. For the forecast apply the buffered word without rounding.
The loss is at most $C_2 A^2\theta^{2l_0} C_3^2d_L$, at most $d_L$
for a fixed sufficiently large $l_0$. All buffers and the marker
record have bounded length. They multiply $L+1$ by a source-dependent
constant. Under \textup{(O)} we may use $C_1=2/\kappa^2$, which gives
the asserted uniformity. The opposite comparison follows by inclusion.
\end{proof}

\subsection{Independent streams sharing one memory}\label{app:parallel}

\paragraph{Fixed number of streams.}
For one stream let $n$ be the number of continuations since the
last reset. Appendix~\ref{app:reset-rates} gives a word $w$ of
length $n$ with probability $4^{-n}/2$ in either direction, after
summing over reset signs. Its signed base-four value is
$b_w=\sum_{i=1}^n\epsilon_i4^{-i}$ in the order used there.
The forward forecast coordinate is $b_w$. In reverse, given $w$,
the sign $\sigma$ has probability $(1+\sigma b_w/2)/2$ and the
coordinate is $\sigma 4^{-n}/(2+\sigma b_w)$.
All words give distinct forward values, including across lengths,
by the first differing digit with zeros appended. The reverse
magnitude lies between $(3/7)4^{-n}$ and $(3/5)4^{-n}$, so it
determines the length. The sign and then the word are also determined.
The varying one-symbol probabilities distinguish these coordinates.

Put $a=4$ forward and $a=8$ backward. For a lower bound take all
$k$ ages equal to $n$, fixing the reverse signs to be positive.
There are $2^{kn}$ vectors of mass at least $c_k4^{-kn}$ each.
Two different vectors differ in some one-symbol marginal by
at least $c_k2^{-an/2}$, by the digit gaps and the displayed
coordinates. No joint forecast can be within a third of this
distance of both in total variation. Choose $n$ least with
$2^{kn}\ge2L$. Pinsker's inequality on the missed vectors gives
loss at least $c'_k2^{-(k+a)n}$ even with random assignment to
the $L$ forecasts.

For the upper bound, at resolution $j\ge1$ keep each word of age
$i<j$ exactly, with its sign when needed. Label the remaining
cells by $i=j$. Forward, these cells keep the first $j$ digits.
Backward, for age $l$ with $j\le l<2j$ keep the sign, age and first
$2j-l$ digits. Merge ages at least $2j$ into one cell.
For every $i\le j$ there are $O(2^i)$ cells of that class, each
of probability $O(4^{-i})$ and diameter $O(2^{-aj/2})$.
For example, a reverse prefix at age $l$ represents
$2^{2l-2j}$ words and its coordinate varies by $O(4^{-2j})$.

Fix an integer $n\ge1$. For ages $l_1,\ldots,l_k$ put
$S_j=\sum_i\min(l_i,j)$. Choose the first $j$ with
$2S_j+aj\ge(2k+a)n$, and use the product cell at that resolution.
Then $j\ge n$ and the overshoot is less than $2k+a$.
Each such cell determines every $\min(l_i,j)$ and hence all
earlier $S_{j'}$ with $j'\le j$. The first-crossing rule is
therefore constant on that cell, so cells selected at different
resolutions cannot overlap.
Each cell contributes at most $C_k2^{-(2k+a)n}$, by independence
and the sum of the marginal quadratic upper bounds for product
forecasts. For $j=n+t$ the sum $S_j$ is
$kn-at/2+O_k(1)$, so the nonnegative deficits
$j-\min(l_i,j)$ sum to $O_k(t+1)$. There are at most
$C_k(t+1)^k$ possible class vectors, each giving at most
$C_k2^{kn-at/2}$ cells. Summing over $t$ gives $O_k(2^{kn})$
states and loss $O_k(2^{-(k+a)n})$. Theorem~\ref{thm:online}
applies to the positive product source at fixed $k$. Adjusting
$n$ by a bounded amount proves part 1.

\begin{proof}[Proof of Theorem~\ref{thm:many}]
In this proof take logarithms, entropies and divergences of discrete
state distributions in base two. The prediction loss stays in nats.

\emph{An atom forces a reset.}
The predictive states are probability measures in the span of the
$|G|$ hidden-state future laws. Conditioning on a letter of positive
probability sends an atom to an atom by stationarity. The probability
of being at an atom is the same one step later, so this event is invariant modulo null sets. The observed
process is ergodic, since it is a factor of a stationary irreducible
finite Markov chain of labelled transitions. If an atom exists, the
atoms therefore have total mass one.

Choose atoms $z_1,\ldots,z_d$ spanning the atoms as measures.
Given $z_i$, the probability $z_i(w)$ of any word $w$ is at least
$\tau p_w$, by the hidden mixture bound. Write $z_i|w$ for the law
after reading $w$. For any finite set $E$ of atoms and any length $l$,
\[
 \sum_{|w|=l}p_w\,\mathbf1_{\{z_i|w\notin E\}}
 \le \frac{\rho(E^c)}{\tau\rho(z_i)}
\]
by stationarity. Choose $E$ so that the sum of these bounds over
$i$ is below one. At every length some word puts all the chosen
atoms in $E$. Their resulting laws are uniformly close as $l$ grows,
since the row diameter in Appendix~\ref{app:online} tends to zero.
On a finite set this implies equality for a sufficiently long such
word. The unnormalized map $z\mapsto z(w\,\cdot\,)$ is linear,
so sends the entire span into the same line. This gives a reset word.

Conversely, a reset word of length $d_0$ occurs in each disjoint
$d_0$-step trial with conditional probability at least $c>0$.
The suffix after its last occurrence determines the state.
For each $l$, the at most $|\mathcal A|^l$ suffixes of length $l$
have total mass at most
$(1-c)^{\lfloor l/d_0\rfloor}$. Their $s$-powers sum to at most
$|\mathcal A|^{l(1-s)}(1-c)^{s\lfloor l/d_0\rfloor}$.
This is summable for $s<1$ near one. Merging equal states only
decreases the sum, so $Z_s=\sum_z\rho(z)^s$ is then finite.

\emph{A code that recovers after overflow.}
Fix $0<s<1$ with $Z_s<\infty$ and $\delta>0$. Keep the set $A_k$
of exact state tuples with probability at least $2^{-ku}$, where
$u=(\log_2 Z_s+\gamma+\delta)/(1-s)$. Summing probability powers gives
\[
 |A_k|\le 2^{k(su+\log_2 Z_s)},\qquad
 \rho^{\otimes k}(A_k^c)\le2^{-k(\gamma+\delta)}.
\]
The following rule uses at most $C_{d_0}(1+k|A_k|)$ states.
Keep an exact prefix of the tuple in a fixed stream order, initially
empty. Update its entries by conditioning their future laws on
the new symbols. Watch the next stream for the reset word, starting
a fresh search when the watched index changes. Append its known
state on completion.
If the result is not a prefix of a tuple in $A_k$, return to the
empty prefix. Whenever all streams complete the reset word together,
override this rule and set the full
tuple if allowed and the empty prefix otherwise. This event has
positive conditional probability bounded below for each fixed $k$.
The two word detectors use bounded space, since one tracks the
current stream and the other tracks the fixed word of identical
tuples. The override clears the first detector and leaves the
second in a known state. It synchronizes the rule, giving a stationary
function of the past.

Over the last $d_0 k^3$ steps, suppose the true tuple has always been
in $A_k$ and stream $i$ has reset in the $i$th successive interval
of $d_0 k^2$ steps, for each $i$, with the whole word inside that
interval. Every stored entry is exact, so no
overflow occurs and the tuple is complete at the cut. The probability
of failure is at most
$d_0 k^3 2^{-k(\gamma+\delta)}+k(1-c)^{k^2}$ by stationarity and a
union bound. For an incomplete prefix, a product of unconditional future laws
costs at most $Ck$ by data processing from the stationary hidden
law. Thus the total expected loss is below $\varepsilon_k$ for
large $k$. Letting $\delta\downarrow0$ and taking the infimum over
$s$ gives the upper bound.

\emph{Converse for bounded total error, with or without a reset.}
Write $H_i,F_i,Z_i$ for past, future and exact predictive state
of stream $i$, and $S$ for the summary. Expanding in the pasts and
using their independence gives
\[
 \sum_i I(H_i;F_i\mid S,H_{<i})\le I(H_{1:k};F_{1:k}\mid S)
                   \le \varepsilon_k/\ln 2,\qquad
 \sum_i I(Z_i;S,H_{<i})\le\log_2 L .
\]
For a uniform independent index $J$ the law of $F_J$ given
$(J,S,H_{<J})$ estimates $Z_J$ with expected total variation
$O(\sqrt{\varepsilon_k/k})$ by Pinsker's inequality. Here the
conditional law given also $H_J$ is $Z_J$ by independence and causality.
Represent $Z_J$ by a finite vector of word probabilities that
determines it, as in Section~\ref{sec:hidden}. Any fixed finite grid
partition with boundaries of $\rho$-measure zero is therefore decoded
with vanishing error. By Fano's inequality its entropy is at most
$k^{-1}\log_2 L+o(1)$, using the second bound. Refine nested grids
of this kind. The mass of the cell containing each point decreases
to its point mass. Monotone convergence of minus its logarithm gives
infinite limiting entropy in the nonatomic case and $H(\rho)$ in the
discrete case. In the latter case this is~\eqref{eq:parallel-rate}
at $\gamma=0$ by convexity of $\log Z_s$ and its derivative at one.

\emph{Converse at exponential accuracy.}
For $\gamma>0$ take any finitely supported distribution $q$ on
the states with $D(q\Vert\rho)<\gamma$. Tuples whose frequencies
are a nearest type to $q$ number $2^{k(H(q)+o(1))}$, have equal
probabilities and together have mass $2^{-k(D(q\Vert\rho)+o(1))}$
by the multinomial formula. For a support of size at least two, their joint future laws have a fixed
positive minimum separation in total variation, by projection
onto a differing coordinate. Call this separation $\eta>0$.
Each forecast lies within $\eta/3$ of at most one tuple law.
With $L$ states the fraction of tuples served by such a forecast
is at most $L/2^{k(H(q)+o(1))}$. Below rate $H(q)$ by a fixed
amount this fraction tends to zero. For every other tuple, every
state incurs at least a fixed positive loss by Pinsker's inequality,
even if the encoder randomizes. Multiplying by the type mass
gives a lower bound of order $2^{-k(D(q\Vert\rho)+o(1))}$,
which exceeds the tolerance since $D(q\Vert\rho)<\gamma$.
Singleton types give the
trivial bound zero.

For completeness, the supremum of $H(q)$ in this argument equals
the infimum in~\eqref{eq:parallel-rate}. On a finite subset $E$
of mass $>2^{-\gamma}$, replace $Z_s$ by
$Z_s(E)=\sum_{z\in E}\rho(z)^s$. The normalized weights
$q_s(z)=\rho(z)^s/Z_s(E)$ satisfy
$(1-s)H(q)+D(q\Vert q_s)=\log_2 Z_s(E)+sD(q\Vert\rho)$.
If the uniform distribution is feasible use $s=0$. Otherwise
continuity gives $0<s<1$ with $D(q_s\Vert\rho)=\gamma$, since
$q_1$ has divergence $-\log_2\rho(E)<\gamma$. Mixing slightly with
$q_1$ handles the strict inequality. As $E$ increases, the minima
converge to the full infimum. Indeed minimizers stay away from one
by the first finite set's positive numerator there. At a limit
point of minimizers compare with every fixed finite partial sum,
then take their supremum. At $s=0$ the full sum is the support
size, its right limit. This proves the claim.
\end{proof}

\paragraph{The two limits for the fixed source.}
Apply Theorem~\ref{thm:many} to the atoms above.
Forward the entropy is $\E(1+2n)=3$ bits, since the age has
mean one. Reverse it increases by
$\Delta=\E h_2((1+b_w/2)/2)$. The fair digits give
$\E b_w^2=\sum_{j\ge1}2^{-j}16^{-j}=1/31$. For $z=b_w/2$,
$|z|\le1/6$ and
\[
 1-h_2((1+z)/2)=\frac1{\ln 2}
         \sum_{j\ge1}\frac{z^{2j}}{2j(2j-1)} .
\]
Keeping the first term or bounding the rest geometrically puts
$1-\Delta$ between $1/(248\ln 2)$ and $36/(35\cdot248\ln 2)$,
as claimed. More generally, splitting each mass
in proportions $u,1-u$ with $5/12\le u\le7/12$ multiplies its
$s$-power by a factor between $2^{(1-s)h_2(7/12)}$ and $2^{1-s}$,
because $\log_2(u^s+(1-u)^s)$ is convex in $s$ with derivative
$-h_2(u)$ at one and attains its maximum over $u$ at $1/2$.
Taking the two infima proves part 2 of Theorem~\ref{thm:parallel}.

\subsection{Storage at a prescribed resolution}\label{app:scale}

In this appendix entropies of discrete variables and mutual information
are measured in bits. The prediction loss uses natural logarithms.
We write $C$ for constants that may change from line to line.

\begin{proof}[Proof of Theorem~\ref{thm:scale}]
The claim is immediate for a constant forecast. Otherwise let
$r=\sqrt{k/\varepsilon}$, so $u=2\log_2 r$. Use the compact set
$K=P\{y\in\Delta_G:y_g\ge\tau\}$ and the projected updates $F_w$
of Appendix~\ref{app:online}. We use three properties. The
whole-future loss from two points of $K$ lies between positive
constant multiples of squared distance. A fixed finite future block
already gives the lower bound. Finally
$\operatorname{Lip}(F_w)\le A\theta^{|w|}$ with $\theta<1$.
All constants here concern one fixed source, never its $k$-fold
product.

\paragraph{Lower bound, allowing joint forecasts.}
Let $U$ be the retained state. Let $H_i$ and $W_i$ be the past
and the chosen finite future block of copy $i$. Write $H_{<i}$
for the earlier copies' pasts in a fixed ordering, and put
$S_i=(U,H_{<i})$. The best forecast given $U$ is the true
conditional law. The information chain rule and projection of
the joint block onto its $i$th component give
\[
 \sum_{i=1}^k I_2(H_i;W_i\mid S_i)
 \le I_2(H_{1:k};W_{1:k}\mid U)
 \le \varepsilon/\log 2.
\]
Conditional on $H_i$ the block $W_i$ is independent of $S_i$.
Thus its law given $S_i$ is the mixture with projected posterior
$\widehat Z_i=\E[Z_i\mid S_i]$, where $Z_i$ denotes the current
$Z$ of copy $i$. The finite-block lower bound yields
$\sum_i\E|Z_i-\widehat Z_i|^2\le C\varepsilon$.

Write $Q_i=\lfloor r Z_i\rfloor$ and
$D_i=Q_i-\lfloor r\widehat Z_i\rfloor$. These integer vectors
satisfy $\sum_i\E|D_i|^2\le Ck$. Comparing each law with the
probability proportional to $2^{-|j|^2}$ on the integer lattice
shows $\sum_i H_2(D_i)\le C'k$. Therefore
\[
 \log_2|\operatorname{range} U|
 \ge I_2(H_{1:k};U)
 =\sum_i I_2(H_i;S_i)
 \ge\sum_i[H_2(Q_i)-H_2(D_i)]
 \ge k\mathcal H(r)-C'k .
\]
The equality uses independence of the pasts. This avoids adding
marginal losses of an arbitrary joint forecast, which need not be valid.

\paragraph{Rounding one stream repeatedly.}
Use a finer grid of spacing $1/R$ with $R=c r$ and $c$ a large
fixed constant. Choose one representative in $K$ from each occupied
cell of $K$. At every step apply the exact one-letter update to the
stored representative and round to the new cell representative.
After $j$ updates from any initialization in $K$ the distance from
the true projected posterior is at most
\[
 A\theta^j\operatorname{diam}K+
 \frac{C}{R}\left(1+\sum_{l\ge1}A\theta^l\right).
\]
To see this, replace each rounding in turn, leaving its entire
following suffix unrounded. Each such suffix contracts the single
perturbation by its word Lipschitz bound. Choose $J=O(1+\log R)$
so the first term is at most $1/R$ for $j\ge J$.
After this time the stored cell is one of at most $C_1$ neighbours
of the true cell, using a fixed distance in grid indices. In
particular the sum of the $k$ single-stream forecast losses is
at most $\varepsilon/2$ when all streams have had $J$ updates,
by choosing $c$ large. Use the product of those forecasts.

\paragraph{Which lists can the recorder keep?}
Let $M$ count the grid cells meeting $K$, so $\log_2 M=O(u)$.
Let $p$ be the law of a true occupied cell at a fixed time.
For each cell $j$ use the code length
\[
 l(j)=-\log_2[(p_j+1/M)/2].
\]
The uniform component bounds every length by $\log_2(2M)$,
and $\E_p l\le\mathcal H(R)+1$. Call a full list good when
$\sum_i l(j_i)\le A_k$, where
\[
 A_k=k(\mathcal H(R)+1)+C_2\sqrt{k}\,u^{3/2}.
\]
There are at most $2^{A_k}$ good lists by summing their probabilities
under the product of the smoothed law. The $k$ true cells are
independent at any fixed time. Hoeffding's inequality gives
\[
 \Pr\{\text{true list is not good}\}
 \le \exp\!\left(-\frac{2C_2^2 u^3}{\log_2^2(2M)}\right)
 \le 2^{-4u}
\]
for $C_2$ sufficiently large. No independence over time is used.

Allow a stored prefix of length $j\le k$ if it agrees, up to the
neighbour allowance above, with the first $j$ cells of some good
list, except for at most $J$ arbitrary positions. Always allow the
empty prefix. The list witnessing permission is never stored.
Counting all prefix lengths, witnesses, exceptional subsets, cells at
exceptional positions and neighbours gives the upper bound
\[
 1+(k+1)2^{A_k}2^k M^J C_1^k
\]
on the state count. The extra $J\log_2 M=O(u^2)$ bits fit within
$O(\sqrt{k}\,u^{3/2})$ since $u=o(k)$. Also
$\mathcal H(R)=\mathcal H(r)+O(1)$.

\paragraph{Recovering after overflow.}
Choose one letter $a$ of probability $p_a\in(0,1)$.
If all $k$ streams emit $a$ at once, set the state to the empty
prefix. Otherwise update all stored cells and, if the prefix
is incomplete, start one more stream in a fixed grid cell.
If the resulting prefix is not allowed, return to the empty prefix.
This is a deterministic transition on the counted states.
The simultaneous letter has a positive conditional probability
bounded below for each fixed $k$. Its most recent occurrence
exists almost surely, and fixes the state independently of any
earlier initialization. This gives a stationary function of the
observed past, with no external clock.

At any time, at most $J$ tracked streams have received fewer
than $J$ updates, since the recorder adds at most one per step.
All other stored cells are neighbours of their true cells. A good
true list therefore prevents overflow even during recovery.
If the last $k+J$ steps have all had good true lists and none
has had a simultaneous letter, every stream is tracked and has
received at least $J$ updates. Otherwise the loss is still
at most $C_3k$, by using a fixed representative for each missing
stream and the uniform upper bound on $K$ for every representative.
The recorder need not recognize the good event. The expected
contribution from its complement is bounded by
\[
 C_3k(k+J)(2^{-4u}+p_a^k)=o(\varepsilon).
\]
Here $2^{-u}=\varepsilon/k$, $\varepsilon\le C_0$ and $u=o(k)$.
Together with the accurate case and the state count this proves
the claim. The construction works at the requested loss, without
multiplying that loss by a fixed constant.
\end{proof}

\paragraph{Why the growth is logarithmic per stream for invertible updates.}
Here is a useful consequence, also for more than two hidden states.
If the output is dependent and every symbol matrix is invertible,
then for fixed positive tolerance
\begin{equation}\label{eq:order-all}
 B_k(\varepsilon)=\Theta(k\log k)
\end{equation}
in both directions, even if the information dimension is unknown.
The upper bound follows by counting cells in a bounded region.
For the lower bound, each $T^x$ preserves $V$ and is invertible
on $V$. The projected map on $K$ is its projective action with
the constant coordinate normalized to one. The inverse on the
image has bounded derivative there, since the normalizing denominator
is bounded away from zero. Equivalently, subtracting the two
normalized inverse images gives a uniform Lipschitz bound. Thus
every one-letter map preserves at least a fixed fraction
$\lambda\in(0,1)$ of distances.

The forecast is nonconstant. By contraction, two words of some
length $N$ map $K$ into sets at distance $g>0$ from each other.
Indeed, take histories with two different forecasts and use long
suffixes of them. Given any more recent suffix, either word has
conditional probability at least $\delta>0$ in the preceding block
by positivity of the reversed model. Expose blocks backwards.
After $j$ blocks, a ball of radius $t$ cannot meet both possible
images if $2t<g\lambda^{Nj}$. At each such step at least $\delta$
of the remaining conditional probability is ruled out. Iterating
shows $\Pr\{|Z_0-z|\le t\}\le C t^\alpha$ for some $\alpha>0$,
uniformly in $z$. In particular no cell has mass above $C'r^{-\alpha}$,
so $\mathcal H(r)\ge\alpha\log_2 r-O(1)$. This proves
\eqref{eq:order-all}. The small-ball argument also appears in
the deterministic-observation comparison in the companion study
of conditional generation~\cite{GenerationRevision}.

\subsection{How much of a word survives in the forecast?}\label{app:ambiguity}

\begin{proof}[Proof of Theorem~\ref{thm:ambiguity}]
Use the scalar coordinate $y_t=Y_t^{(1)}$. A dependent two-state
source has a nonconstant one-letter probability as a function
of the hidden prior. Otherwise the observations would be independent.
Thus $V$ is the full space and the entropy of a grid for $y_t$
differs from that for $Z_t$ by $O(1)$.

Write $W_j=X_{-j+1:0}$, exposing observations from newest to oldest,
and put $R_w=|\det T_w|/p_w^2$, $R_\varnothing=1$. The distance
between two updated scalar probabilities is the old distance
times a factor between $cR_w$ and $CR_w$. Indeed the derivative
has denominator equal to the square of the likelihood of the word.
On the posterior support both hidden probabilities are bounded
below, so the likelihood is uniformly comparable to $p_w$.
The same bounds hold on its convex hull. By contraction and the
nonzero diameter of the support,
$R_w\le C'\theta^{|w|}$. Adding an older letter changes $R_w$
by a factor bounded above and below away from zero, by positivity
of the reversed source and invertibility. The ergodic theorem for
the determinants and the Shannon--McMillan--Breiman theorem
applied in reverse reading order give
\[
 -j^{-1}\log_2 R_{W_j}\longrightarrow\chi>0
 \quad\text{almost surely}.
\]
Here ergodicity follows from strict positivity of the hidden
transition matrix and the stationary construction.

\paragraph{Exact knowledge of the posterior.}
For each $j$, the pair $(y_0,W_j)$ determines $y_{-j}$ by
inverting the updates. Conversely $(y_{-j},W_j)$ determines
$y_0$. Since $y_{-j}$ predicts all later observations, the
conditional law of $X_{-j}$ given $(y_{-j},W_j)$ equals that
given $y_{-j}$ alone. The chain rule in newest-first order gives
\begin{equation}\label{eq:lostletters}
 H_2(W_n\mid y_0)=\sum_{j=0}^{n-1}H_2(X_{-j}\mid y_0,W_j)=na .
\end{equation}
This identity allows overlaps of any size.

\paragraph{A rounded posterior.}
Write $L=\log_2 r$ and $Q=\lfloor r y_0\rfloor$. Fix $0<\eta<1$.
Take $n=\lceil(1+\eta)L/\chi\rceil$. With probability tending to
one, $R_{W_n}\le 2^{-(1+\eta/2)L}$. On those words the possible
current posteriors lie in an interval of length $O(1/r)$.
Even on the other words the grid entropy is at most $L+O(1)$.
Thus $H_2(Q\mid W_n)=o(L)$ and
\[
 H_2(Q)\le H_2(W_n)-na+o(L)=n(h-a)+o(L)
\]
by~\eqref{eq:lostletters} and conditioning.

For the other bound take $n=\lfloor(1-\eta)L/\chi\rfloor$.
With probability tending to one,
$R_{W_j}\ge 2^{-(1-\eta/2)L}$ simultaneously for $0\le j\le n$.
This follows from the almost sure limit, first for all sufficiently
large $j$ and then for the finitely many earlier indices.
Given $(Q,W_j)$ choose any point of the posterior support whose
image under $W_j$ belongs to cell $Q$. On the event above its
distance to $y_{-j}$ is at most $C2^{-\eta L/2}$, uniformly in $j$.

Choose a finite interval partition $B$ with boundaries of zero
posterior mass and $H_2(X_0\mid B(y_0))\le a+\eta$.
Such partitions follow by increasing finite partitions with mesh
tending to zero and conditional expectation convergence. The
estimate recovers $B(y_{-j})$ with probability of error $o(1)$
uniformly in $j$, by stationarity and the boundary condition.
The conditional entropy of this finite label given $(Q,W_j)$ is
therefore $o(1)$ by the bound
$h_2(p)+p\log_2 |B|$ for a partition with $|B|$ cells and error
probability $p$, where $h_2$ denotes binary entropy. Hence
\[
 H_2(X_{-j}\mid Q,W_j)\le a+\eta+o(1),\qquad
 H_2(Q)\ge H_2(W_n)-n(a+\eta+o(1)).
\]
Divide both bounds by $L$ and let $\eta$ decrease to zero.
This proves the dimension claim, and~\eqref{eq:scale} gives the
storage law. Reversal preserves $h$ and $p_x$ and replaces $T^x$
by a matrix similar to its transpose. Thus it preserves $\chi$.

\paragraph{A bounded remainder for disjoint images.}
In this case $y_0$ identifies the latest letter, so $a=0$.
Let $T$ be the first $j$ with $R_{W_j}\le 1/r$.
The exponential upper bound and bounded one-letter ratios give
$T\le N=O(1+L)$ deterministically and $R_{W_T}\asymp 1/r$.
The stopped word confines $y_0$ to an interval of length $O(1/r)$.
Conversely, different stopped words give sets separated by
$c'/r$: their common recent suffix has not stopped, and it maps
the positive gap between the two different next images to at least
this distance. No stopped word extends another in newest-first
order. Each cell therefore meets a bounded number of such sets and
\[
 H_2(Q)=H_2(W_T)+O(1).
\]

For clarity we justify the expectations at the random length.
The entropy of a stationary block of length $l$ is $lh+O(1)$,
since its mutual information with the preceding past is at most
the entropy of the hidden state. This estimate is uniform even
when the initial hidden law is changed. Couple two runs by a
common draw of the next letter and hidden state with some fixed
positive probability at every step until they agree, then use
identical draws. A geometric waiting time and the letters up to
that time describe either output given the other with bounded
expected information. The expected sum of the bounded rewards
$-\log_2|\det T^x|$ changes by $O(1)$ for the same reason.

Apply these estimates to the reversed source for the $N-T$
letters yet to be exposed, conditional on the stopped word. The
remaining law starts from some hidden distribution, and its length
is known given that word. Subtracting from the fixed-length
entropy and expected reward yields
\[
 H_2(W_T)=h\E T+O(1),\qquad
 \E\sum_{j<T,\ j\ge0}-\log_2|\det T^{X_{-j}}|
     =(\chi+2h)\E T+O(1).
\]
The event of stopping at a particular word $w$ has probability
$p_w$. Consequently
\[
 L+O(1)=\E[-\log_2 R_{W_T}]=\chi\E T+O(1).
\]
It follows that $H_2(Q)=(h/\chi)L+O(1)$, proving the sharper
claim by~\eqref{eq:scale}.
\end{proof}

\clearpage
\phantomsection
\label{sup:start}
\pdfbookmark[1]{Supporting notes on cycles, observable words, and prediction memory}{supstart}
\begin{center}\Large\bfseries Supporting notes on cycles, observable words, and prediction memory\end{center}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supplement.\arabic{section}}
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHequation}{sup.\arabic{equation}}

These notes examine what short observations reveal about a hidden
source. They cover observed Markov chains, cycles, recovery from
word probabilities and bounds for next-symbol forecasts. The main
article gives the proofs for time reversal, deterministic updates
and shared storage.

The loss definitions are those of Section~\ref{sec:setup} of the main paper.
Its Theorem~\ref{thm:whole-future} compares whole-future loss with squared
error in the conditional hidden-state distribution. References point to the main text above.
Results concerning observable words and cycles below are additional
conclusions and are not assumptions of the main paper's results.

\section{Scalar cycle data}

\subsection{What scalar cycle data preserve}

For an observed Markov chain with transition matrix $P$, give
symbol $i$ weight $d_i$ and set $D=\diag(d_1,\ldots,d_n)$.
The trace of $(PD)^k$ sums the weights of all closed walks of length
$k$. Each walk contributes the product of its transition probabilities
and symbol weights. With $\mathcal Z_D(P;z)=\det(I-zPD)^{-1}$, the
coefficient of $z^k$ in $\log\mathcal Z_D(P;z)$ is $\tr((PD)^k)/k$.

If $\pi$ is the positive stationary
distribution and $\Pi=\diag(\pi_1,\ldots,\pi_n)$, the reverse chain has
matrix $P^\leftarrow=\Pi^{-1}P^{\mathsf T}\Pi$. Since diagonal
matrices commute,
\begin{equation}\label{eq:reversal}
 \det(I-zP^\leftarrow D)=\det(I-zP^{\mathsf T}D)
   =\det(I-zDP)=\det(I-zPD).
\end{equation}
Thus the two directions have identical scalar cycle data. The
coefficient of $z^{|J|}\prod_{j\in J}d_j$ in the determinant is
$(-1)^{|J|}$ times the principal minor indexed by $J$ \cite{Loewy}.
For a hidden chain, reversal sends each symbol matrix $T^a$ to
$\Pi^{-1}(T^a)^{\mathsf T}\Pi$, with $\Pi$ formed from the stationary
hidden law. The determinant with separate scalar weights for the
symbols is again preserved. The next section compares the prediction
losses of sources with precisely this ambiguity.

\section{An observed chain with different memory costs}\label{sec:reversal}

In an observed Markov chain, conditional on the next symbol the
remaining future has the same law for every past. The KL chain rule
therefore equates next-symbol and whole-future loss. A fixed chain
allows exact prediction with one state per distinct transition row.
The power law below concerns growing alphabets with smaller budgets.

Let $n\ge4$ be even and fix $0<\gamma<1$. Let $g_i=1$ on the first
$n/2$ symbols and $g_i=-1$ on the rest. Define
\begin{equation}\label{eq:pair}
 h_i=-1+\frac{2i-1}{n},\qquad
 P_{ij}=\frac{1+\gamma g_i h_j}{n},\qquad
 P^\leftarrow_{ij}=\frac{1+\gamma h_i g_j}{n}.
\end{equation}
Both matrices are positive and doubly stochastic because the two
vectors have mean zero. The stationary distribution is uniform.
By \eqref{eq:reversal} their scalar cycle determinants agree for
every choice of scalar weights.

Forward, it suffices to remember the sign $g_{X_t}$ of the current
symbol. In reverse, the forecast depends on its position $h_{X_t}$
on a grid. With fewer than $n$ states some grid points must share
a forecast. The next theorem finds the best such grouping.

Write
\[
 \phi(x)=\tfrac12\bigl((1+\gamma x)\log(1+\gamma x)
                  +(1-\gamma x)\log(1-\gamma x)\bigr),\qquad
 w(x)=\phi''(x)=\frac{\gamma^2}{1-\gamma^2x^2}.
\]
For a consecutive block $I$ of indices, let $\bar h_I$ be the mean of
the $h_i$ over $I$.

\begin{theorem}\label{thm:memory}
The forward loss is zero for $L\ge2$. In the reverse direction,
put $K=\min(L,n)$. The minimum excess log loss is
\begin{equation}\label{eq:opt}
 R_{n,L}^{\leftarrow}
  =\frac1n\min_{\mathcal I}
     \sum_{I\in\mathcal I}
       \left(\sum_{i\in I}\phi(h_i)-|I|\phi(\bar h_I)\right),
\end{equation}
where $\mathcal I$ ranges over partitions into $K$ nonempty
consecutive blocks. In particular, exact prediction in the reverse
direction requires $n$ states. For $1\le L\le n/2$ the reverse loss
is bounded above and below by positive constants depending only on
$\gamma$ times $L^{-2}$. If $L\to\infty$ and $L/n\to0$, then
\begin{equation}\label{eq:sharp}
 L^2R_{n,L}^{\leftarrow}\ \longrightarrow\
  \frac1{48}
  \left(\int_{-1}^{1}w(x)^{1/3}\,dx\right)^3 .
\end{equation}
If $k=n-L\ge1$ and $k=o(n)$, then
$R_{n,L}^{\leftarrow}\sim \gamma^2 k/n^3$.
With one state the loss in both directions is $n^{-1}\sum_i\phi(h_i)$.
\end{theorem}

\begin{proof}
The forward predictor stores the current sign. For reverse
prediction, write $q(x)_j=(1+\gamma x g_j)/n$, so symbol $i$ has
forecast $q(h_i)$. The best forecast in state $s$ is
$q(\E[h_{X_t}\mid S_t=s])$, since $q$ is affine. Summing the relative
entropy over the two halves of the alphabet gives
\[
 \KL(q(x)\Vert q(y))=\phi(x)-\phi(y)-\phi'(y)(x-y).
\]
This loss is positive for $x\ne y$. By Section~\ref{sec:setup}, we
can assign each point to a single state. For two forecasts with
parameters $a<b$, the difference in their costs is affine in $x$
with slope $\phi'(b)-\phi'(a)>0$. Assigning each point to its cheapest
forecast, with ties going to the smaller parameter, therefore makes
each group consecutive. Strict convexity shows that splitting a
group of two or more points decreases the loss. The optimal partition
therefore uses $\min(L,n)$ groups, which gives \eqref{eq:opt}.
To compute the minimum, minimize over the endpoints of
the last block and solve the same problem on the preceding points.
Cumulative sums of $h_i$ and $\phi(h_i)$ give each block's cost.
With one state the forecast is uniform in both directions. By
stationarity the two conditional entropies agree, so the reverse
formula gives the common loss.

For a block $I$ of $m$ points, let $J_I$ be the interval formed by the
$m$ grid cells of length $2/n$ centred at those points. Write
$\Delta_I=2m/n$. Taylor's theorem and the squared deviations from
the block mean give
\begin{equation}\label{eq:block}
 \frac1n\left(\sum_{i\in I}\phi(h_i)-m\phi(\bar h_I)\right)
 =\frac{w(\xi_I)}{48}
       \left(\Delta_I^3-\frac{4\Delta_I}{n^2}\right)
 \quad(\xi_I\in J_I).
\end{equation}
For a block of one point both sides vanish. The $L$ widths sum to
two. Jensen's inequality gives $\sum_I\Delta_I^3\ge8/L^2$.
Using $w\ge\gamma^2$, the lower bound is therefore
$\gamma^2(L^{-2}-n^{-2})/6$. Blocks of sizes differing by at most
one give the upper bound $O_\gamma(L^{-2})$.

For an optimal partition with $L\to\infty$ and $L/n\to0$, the same
estimates give $\max_I\Delta_I=O_\gamma(L^{-2/3})$. Since $w$ is
positive and continuous, we can replace
$w(\xi_I)\Delta_I^3$ by $(\int_{J_I} w^{1/3})^3$ with relative
error $o(1)$ uniformly in the blocks. The linear terms in
\eqref{eq:block} together contribute $O_\gamma(n^{-2})$.
Jensen's inequality on the block integrals gives the lower limit
in \eqref{eq:sharp}. For the upper limit, start with $L$ intervals
having equal integrals of $w^{1/3}$ and round the endpoints to
the nearest grid boundaries. Before rounding, their widths are
bounded above and below by constant multiples of $L^{-1}$.
Rounding changes each integral by $O_\gamma(n^{-1})=o(L^{-1})$,
and all blocks remain nonempty for large $n$. These blocks attain
the upper limit.

When $k=n-L$ is small relative to $n$, the inequality
$m(m^2-1)\ge6(m-1)$ in \eqref{eq:block} gives a lower bound of
$\gamma^2 k/n^3$. To attain it asymptotically, pair the $2k$
grid points nearest zero into $k$ adjacent pairs and give each
remaining point its own state.
The curvature on the paired cells is $\gamma^2(1+o(1))$.
\end{proof}

Appendix~\ref{app:chain-geometry} formulates the same grouping
principle for next-symbol forecasts of a stationary process.

\section{Recovering prediction rates from words and cycles}\label{sec:rate-recovery}

The reset family and its parameters are defined in Appendix~\ref{sec:reset-family}
of the main paper. Theorem~\ref{thm:reset-rates} there gives the rate
formulas used in this section. We retain the observable-data results here
separately from the main paper's comparison of time directions.

\subsection{Recovering the exponents and their directions}

Suppose the source belongs to this family, with unknown parameters,
symbol roles and direction of observation. The scalar determinants
give an unordered pair of exponents. To assign them to the two
directions, we use a measurement that records the order of three
labels around a cycle. Choose a
$d$-by-$d$ unitary matrix $U_j$ for each symbol $j$. Taking the
trace still removes the choice of starting point. For an observed
chain on $\{1,\ldots,n\}$ with transition matrix $P$, let the $(i,j)$ block of
$\mathcal T_U(P)$ be $P_{ij}U_j$. The matrix-weighted Token
$L$-function for closed walks is
\begin{equation}\label{eq:cycle}
 \mathcal Z_U(P;z)=\det(I-z\mathcal T_U(P))^{-1}
   =\prod_c \det\bigl(I-z^{|c|}p(c)U(c)\bigr)^{-1}.
\end{equation}
The product in this weighted cycle formula \cite{BowenLanford,BerstelReutenauer}
runs over directed closed walks of least period equal to their length,
up to cyclic rotation. It includes loops and allows
immediate backtracking. The probability weight $p(c)$ is the product
of the transitions along $c$. The matrix $U(c)$ is the ordered product
of the matrices at each visit. A cyclic rotation leaves the
determinant factor in \eqref{eq:cycle} unchanged.

Expanding the logarithm at zero gives
$\sum_{k\ge1}z^k\tr(\mathcal T_U(P)^k)/k$. A walk of least period
$\ell$ has $\ell$ distinct starting positions. Its $m$th repetition
contributes $z^{m\ell}p(c)^m\tr(U(c)^m)/m$ after division by
$k=m\ell$. Summing these repetitions gives the logarithm of the
factor for $c$.
The sum of absolute values of the length-$k$ trace terms before
division by $k$ is at most $d\,\tr(P^k)\le dn$, which gives absolute
convergence for $|z|<1$.

For a hidden chain, replace the matrix inside the inverse determinant
by $I-z\sum_x d_x T^x\otimes U_x$. The variables $d_x$ select the
labels in a coefficient. Comparing the probabilities of oriented
cycles is a classical test of reversibility
\cite[Section~1.5]{Kelly}. We will extract the difference between
the two orientations of a triangle.

For the stability bounds, take a compact parameter class inside
the strict inequalities defining the family, with all probabilities
and the quantities $|h t_i|$ bounded below.

\begin{theorem}\label{thm:recover-rates}
The one-symbol scalar determinants recover $\beta_2,\beta_4$
as an unordered pair. Two-symbol scalar traces and one cubic
coefficient with $2$-by-$2$ unitary weights assign the two
exponents to their directions. All the quantities used can be
computed from observable word probabilities through length three.

The classification is stable and the exponents change by
$O(\eta)$ under errors at most $\eta$ in those probabilities,
for sufficiently small $\eta$ on a compact class. Direct word
counts also recover the exponents from words through length
three. Words through length two are insufficient even when the
direction is known.
\end{theorem}

\begin{proof}
In coordinates given by total mass and hidden-sign contrast, the
row matrices are
\[
 A_i=p_i\begin{pmatrix}1&t_i\\0&r_i\end{pmatrix},\qquad
 B_\sigma=v\begin{pmatrix}1&0\\\sigma h&0\end{pmatrix}.
\]
The change of coordinates is a scalar multiple of an orthogonal
matrix, so reversal still transposes them. The one-label determinant
$\det(I-zT^x)$ has degree two for $A_i$, with eigenvalues
$p_i,p_i r_i$, and degree one for $B_\sigma$, with eigenvalue $v$.
This determines the label roles, $p_i,r_i,v$, and the two roots in
Theorem~\ref{thm:reset-rates}. Every scalar determinant for the sum of
weighted label matrices is invariant under transposition.

Choose any active label $A_i$ and order the two reset labels as
$B_1,B_2$. Put
\[
 D=\tr(A_iB_1)-p_i v,\qquad
 \Delta=\tr(A_iB_1B_2)-\tr(A_iB_2B_1).
\]
In forward time $B_1B_2=vB_1$ and $B_2B_1=vB_2$, while
$\tr(A_iB_1)+\tr(A_iB_2)=2p_iv$. Thus $\Delta=2vD$
forward and $\Delta=-2vD$ in reverse. Here $D=\pm p_ivht_i\ne0$.
For the three labels choose $U_{A_i}=\mathrm i X$,
$U_{B_1}=\mathrm i Y$, $U_{B_2}=\mathrm i Z$, where
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
In the logarithm of the inverse determinant of
$I-z\sum_x d_xT^x\otimes U_x$, the coefficient of
$z^3d_{A_i}d_{B_1}d_{B_2}$ is $2\Delta$. Indeed the two
orientations have Pauli traces $2$ and $-2$ and three cyclic
rotations each. Every matrix-weighted determinant through degree
two is invariant under reversal, since traces of two factors
are unchanged by exchanging the factors. Thus degree three
is needed for cyclic measurements to assign the directions.

To recover these quantities from word probabilities, choose a
pair $x,y$ with $\Pr(xy)\ne\Pr(x)\Pr(y)$. For example the normalized
deviation for $A_iB_\sigma$ is $\sigma ht_i$ forward, and the pair
table transposes under reversal. Form the $2$-by-$2$ matrix $H$ of
probabilities $\Pr(uv')$ with rows $u\in\{\varnothing,x\}$ and
columns $v'\in\{\varnothing,y\}$. Its determinant is the pair
deviation $\Pr(xy)-\Pr(x)\Pr(y)$. Form $H_a$ with entries $\Pr(uav')$.
The factorization in Proposition~\ref{prop:triple-rank} gives
$H_aH^{-1}$ as the matrix for symbol $a$ in a common basis, so it
can be used in the trace and determinant calculations.

Choose the empirical pair gap with the largest absolute value.
On the compact class the selected determinant, the continuation
eigenvalue gaps, and $|D|$ are bounded away from zero. To distinguish
the two kinds of labels when the word probabilities have errors,
choose a threshold below half the uniform lower bound on the smaller
continuation eigenvalue. A reset has a zero eigenvalue, and the
magnitude of its estimate stays below the threshold for small errors.
Inversion, simple eigenvalues, and the root equations in
Theorem~\ref{thm:reset-rates} then give the required local Lipschitz
bounds. The root derivatives are controlled since
$\sum_i(p_i r_i^a)^{s_a}\log(p_i r_i^a)$ is bounded away from zero.

For the direct calculation define
$J(w)=\Pr(w)/\prod_j\Pr(w_j)-1$. Choose an ordered pair $xy$
with $C=J(xy)\ne0$, and form
$(J(xxy)/C-1,\ J(xyy)/C-1)$. In forward time this gives
$(r_i,0)$ with $x=A_i$. In reverse it gives $(0,r_i)$ with
$y=A_i$. This follows from applying $f_i$ twice and from the
reset to zero. In particular all active roles and contractions
are recovered, and $p_i$ is the corresponding marginal.
The same gap conditions give stability. In either direction,
$\Delta=2v\{\Pr(A_iB_1)-\Pr(B_1A_i)\}$, so the marked coefficient
records a difference already present in the pair probabilities.
Those probabilities and the marginals depend on the masses and
$h t_i$ and are independent of $r_i$. A small decrease in one
$r_i$ shrinks its image interval about $t_i\in I$, so it preserves
inclusion and separation. It changes both roots in
Theorem~\ref{thm:reset-rates}, which proves the lower bound on
word length.
\end{proof}

\paragraph{Number of observations.}
Both calculations use the same short-word probabilities. On the
compact class in Theorem~\ref{thm:recover-rates}, either estimates
the two exponents to accuracy $\varepsilon$ and assigns their
directions with probability at least $3/4$ using
$O(\varepsilon^{-2})$ consecutive symbols. This order is optimal
if the class contains a local interval along which a contraction
varies with the other parameters fixed. Appendix~\ref{app:sample-rates}
proves these bounds.

\subsection{Recovering the whole law from three-symbol words}

The next result recovers the entire stationary law within a specified
class of hidden-state models. This also determines every finite-memory
loss and therefore both loss curves. The rank condition is the one
used in the word calculation above. Write $p(w)=\Pr(w)$, and let
$K=(p(xy))_{x,y\in\mathcal A}$ be the table of adjacent pairs.

\begin{proposition}\label{prop:triple-rank}
Suppose the source has a representation with at most $n$ hidden
states and $K$ has rank $n$. The probabilities of three consecutive
symbols determine the entire stationary law within this class.
They determine both whole-future loss curves $d_L^\to$ and
$d_L^\leftarrow$, and hence their exponents when they exist.
In the class with at most two hidden states, three symbols always
suffice, including when $K$ has rank one.
\end{proposition}

\begin{proof}
Choose $n$ row letters $U$ and $n$ column letters $V$ so
$H=(p(uv))_{u\in U,v\in V}$ is invertible. For a letter $x$ let
$H_x=(p(uxv))_{u\in U,v\in V}$. Write $p(V)$ as a row and $p(U)$
as a column. The formula
\[
 p(x_1\cdots x_k)=p(V)H^{-1}
    (H_{x_1}H^{-1})\cdots(H_{x_k}H^{-1})p(U)
\]
follows by factoring $H=MN$ and $H_x=MT^xN$, with rows
$\pi T^u$ in $M$ and columns $T^v\mathbf 1$ in $N$.
The loss curves are determined by this word law and its reversal.

One hidden state gives a product law. To cover the remaining case
with two hidden states, assume $K$ has rank one. Then $K$ is the
product of its marginals.
The pair deviations are the pairings of the rows
$\pi T^x-p(x)\pi$ with the columns $T^y\mathbf 1-p(y)\mathbf 1$.
The rows lie in the line annihilating $\mathbf 1$, and the
columns lie in the line annihilated by $\pi$. The pairing between
the lines is nonzero. Since every pair deviation vanishes,
one of the two families must vanish identically. In either case,
multiplying the labelled matrices gives $p(w)=\prod_i p(w_i)$.
\end{proof}

This reconstruction from pair and triple probabilities is the
classical observable-operator method \cite{CarlylePaz,HsuKakadeZhang}.
Three-observation identification is also known for ordinary hidden
Markov models with linearly independent emissions and an invertible
hidden transition matrix \cite{GassiatCleynenRobin}. Here the rank
condition is stated for a source that emits on transitions, and
the reconstruction uses exact probabilities. The explicit exponent
formulae in Theorem~\ref{thm:recover-rates} also give stability under
errors in those probabilities.

\subsection{Recovering the law from cycles}

For two hidden states, the scalar cycle determinant determines the
law up to the ambiguity already seen in the fixed example.
A cubic measurement can resolve that ambiguity.

\begin{proposition}\label{prop:two-state-cycle}
For a positive two-hidden-state source, the scalar cycle determinant
with separate symbol weights determines the observed law up to
reversal. If the law differs from its reverse, one matrix-weighted
cubic coefficient selects the observed direction.
\end{proposition}

\begin{proof}
The determinant gives all single traces and pair traces. For
$X_x=T^x-\tfrac12\tr(T^x)I$ it therefore gives the Gram table
$G_{xy}=\tr(X_xX_y)$. The alternating form
$F(X,Y,Z)=\tr(X[Y,Z])$ on the three-dimensional space of traceless
matrices satisfies
$F(X,Y,Z)^2=-2\det(\tr(X_iX_j))_{1\le i,j\le3}$
for $(X_1,X_2,X_3)=(X,Y,Z)$. This follows by checking a diagonal
traceless matrix and the two off-diagonal matrix units as a basis.
If the $X_x$ span at most a plane, all these values are zero.
Otherwise the Gram table gives the coordinates in a basis
of three labelled matrices, and all values of $F$ are fixed
up to one common sign. Transposition reverses that sign, and
the marked cubic for the basis triple distinguishes the signs.
The ordered triple traces now follow from their differences
and from $XY+YX=\tr(XY)I$ for traceless matrices.

The traces through degree three determine all word traces by the
two-by-two trace identities \cite{Sibirskii}. With
$Q=\sum_x T^x$ and $\lambda=\tr Q-1$, its stationary projection
is $E=(Q-\lambda I)/(1-\lambda)$. Hence the traces determine
$p(w)=\tr(ET^w)$. Transposing the labelled matrices transposes
this projection and reverses each word in the resulting law.
Thus the at most two choices give exactly the ambiguity claimed.
\end{proof}

With more hidden states, short cycles determine the law under a
condition on a known collection of reset symbols. Word probabilities
use the initial distribution $\pi$ and the final vector $\mathbf 1$
of a hidden path. A trace closes the path and sums over its starting
state. The reset symbols in the next theorem let us recover the
missing initial and final information. Each reset has rank one
because its next hidden-state distribution is fixed by that symbol.

\begin{theorem}\label{thm:reset-frame}
Let a source with $n$ hidden states have positive labelled matrices,
including $n$ designated resets $R_i=u_i v_i^{\mathsf T}$. Suppose
the $u_i$ form a basis and the $v_i$ form a basis. Then the ordered
traces $\tr(T^{x_1}\cdots T^{x_k})$ for $k\le3$ determine all
labelled matrices up to one simultaneous similarity, among such
sources with the same reset labels. Thus scalar and matrix-weighted
cycle coefficients through degree three determine both loss curves.
The adjacent-pair table has rank $n$, so the curves are also
determined by observed words of length three.
\end{theorem}

\begin{proof}
Take positive factors and write $C_{ij}=v_i^{\mathsf T}u_j$.
Scale each pair of factors reciprocally so $C_{1j}=1$ for $j>1$.
The one- and two-step traces give
$C_{ii}=\tr R_i$ and $C_{j1}=\tr(R_1 R_j)$ for $j>1$.
For distinct $i,j>1$ the triangle gives
$C_{ij}=\tr(R_1R_iR_j)/C_{j1}$. Thus $C$ is known.
Let $U$ have columns $u_i$ and $V$ rows $v_i^{\mathsf T}$, so
$C=VU$ is invertible. For every symbol $x$,
\[
 (VT^xU)_{ij}=\frac{\tr(R_iT^xR_j)}{C_{ji}},\qquad
 U^{-1}T^x U=C^{-1}(VT^xU).
\]
All the denominators $C_{ji}$ are positive. The matrix of the
hidden chain is $Q=\sum_x T^x$. Since $Q$ is positive and stochastic,
$E=\lim_{k\to\infty}Q^k=\mathbf1\pi$. The probability of the
word $w$ is $\tr(ET^w)$, which can now be calculated in the
recovered basis.

For distinct $x,y,z$ the scalar coefficient in the logarithm of
the inverse determinant gives the sum of the two cyclic
orientations. One system of unitary weights gives all the
differences. Choose distinct real numbers $s_x$ and let $\xi_x$
be the unit vector in the direction $(1,s_x,s_x^2)$. With the
Pauli matrices from Theorem~\ref{thm:recover-rates}, use
$U_x=\mathrm i(\xi_{x,1}X+\xi_{x,2}Y+\xi_{x,3}Z)$. Then
$\tr(U_xU_yU_z)=2\det(\xi_x,\xi_y,\xi_z)$, which is nonzero for three
distinct symbols by the Vandermonde determinant. The marked
coefficient gives the difference of the two orientations times
this trace. For repeated letters the scalar coefficient suffices.
Finally, the reset-pair submatrix of $K$ has entries
$(\pi u_i)C_{ij}(v_j^{\mathsf T}\mathbf 1)$. It is invertible by
positivity and the two basis conditions.
\end{proof}

The triangle calculation of $C$ is related to recovering a Gram
matrix from products of overlaps of rank-one orthogonal projectors
\cite{ChienWaldron}. Here the incoming and outgoing vectors may differ,
and triangles with two reset matrices recover every other symbol
matrix. The following family shows that the hypotheses can hold
with different exponents in the two time directions.

\begin{proposition}\label{prop:higher-reset-rates}
For each $n\ge2$ and $0<P<1$ there is a family of positive sources
with $n$ hidden states satisfying Theorem~\ref{thm:reset-frame}.
For all sufficiently small $r>0$, its whole-future loss curves have
orders $L^{-\beta_2}$ forward and $L^{-\beta_4}$ in reverse, where
\[
 \beta_a=-\log_n(Pr^a),\qquad a=2,4 .
\]
The pair probabilities are independent of $r$, so two-symbol words
do not determine the exponents. Closed-cycle coefficients through
degree two also fail to assign the exponents to their directions.
\end{proposition}

There are $n$ continuation symbols and $n$ reset symbols. At age
$k$ after a given reset, the $n^k$ forecasts are separated on the
scale $r^k$ forward and $r^{2k}$ backward. Their spacing and the
probability $P^k$ of reaching that age give the two exponents.
Appendix~\ref{app:many-resets} proves the bounds and constructs
memory updates attaining both orders.

\subsection{Limits of recovery from short data}

When there are more than two hidden states, positivity alone
does not give the rank condition in
Proposition~\ref{prop:triple-rank}. The following families show
that short probabilities can then conceal changes in both
exponents. The ambiguity can persist even when short cycle
measurements are also given.

\begin{theorem}\label{thm:delayed-contrast}
For each $d\ge2$ there is a four-symbol family of strictly positive
stationary sources with $d+1$ hidden states, indexed by sufficiently
small $r>0$. Word probabilities through length $d$ and ordered
cycle traces through length $d-1$ are independent of $r$. Yet the
whole-future losses have exact orders
\[
 d_L^\to\asymp L^{-[1+2\log_2(1/r)]},\qquad
 d_L^\leftarrow\asymp L^{-d[1+4\log_2(1/r)]}.
\]
At $d=4$, even the combination of all three-symbol words and all
matrix-weighted cubic coefficients leaves both exponents undetermined.
At $d=2$, varying the reset strengths along with $r$ gives two
sources with three hidden states, identical triple probabilities,
and different exponents.
\end{theorem}

A continuation first changes one contrast of the hidden state.
Further continuations move it through $d$ coordinates before a
reset registers the change in an observed probability. Its rate
of contraction changes the spacing of forecasts in both directions.
Appendix~\ref{app:delayed-contrast} gives the construction and the
matching loss bounds.

\setcounter{section}{0}
\renewcommand{\thesection}{S\Alph{section}}
\renewcommand{\theHsection}{notesappendix.\arabic{section}}

\section{Proofs for observable-data results}

\subsection{Sample bounds from observed words}\label{app:sample-rates}

On a compact class, overlapping length-three word frequencies from
$N$ consecutive observations have variance $O(1/N)$. For separated
blocks, condition on the hidden state after the first block. The
hidden transition matrix has second eigenvalue $\sum_i p_i r_i<1$
uniformly, so the covariances form a summable geometric series.
Theorem~\ref{thm:recover-rates} then gives an accuracy $\varepsilon$
with probability at least $3/4$ using $O(\varepsilon^{-2})$
observations for either recovery rule.

This order is optimal whenever the parameter class contains a
nontrivial local interval varying one contraction factor $r_i$
with all other parameters fixed. Along such an interval the exponent varies with nonzero
derivative, by its root equation. A parameter change of size
$c\varepsilon$ can therefore separate two exponent values by
more than $2\varepsilon$. The full hidden and observed $N$-step
laws have KL divergence $O(N\varepsilon^2)$ by the chain rule
and strict positivity. Data processing gives the same bound for
the observed laws. Pinsker's inequality then rules out a
successful test of the two values with probability $3/4$ when
$N$ is a sufficiently small multiple of $\varepsilon^{-2}$.

\subsection{Independent reset vectors}\label{app:many-resets}

We prove Proposition~\ref{prop:higher-reset-rates}. Work in an
orthonormal basis whose first vector is the normalized all-ones
vector. A probability row in the new coordinates is proportional
to $(1,x^{\mathsf T})$, where $x\in\mathbb R^{n-1}$ records its
contrasts. Take two sets $t_i,a_j$ of $n$ small, affinely
independent vectors, with $\sum_i t_i=\sum_j a_j=0$. Choose them
so that for each $j$ the numbers $a_j^{\mathsf T}t_i$ are distinct.
For example, one can rotate one centered simplex relative to the
other to avoid the finitely many orthogonality conditions. Put
\[
 A_i=\frac{P}{n}\begin{pmatrix}1&t_i^{\mathsf T}\\0&rI\end{pmatrix},
 \qquad R_j=\frac{1-P}{n}
    \begin{pmatrix}1\\ a_j\end{pmatrix}
    \begin{pmatrix}1&a_j^{\mathsf T}\end{pmatrix}.
\]
In the original hidden coordinates all entries are positive for
small vectors and small $r$, by comparison with the projection onto
the constant vector. Their sum has first row and column equal to
those of that projection in the new basis. The hidden stationary law
is uniform, and reversal transposes each matrix.
The reset vectors form a basis since the $a_j$ are affinely
independent.

A reset $j$ sends the contrast to $a_j$ and has probability
$(1-P)(1+x^{\mathsf T}a_j)/n$ in either direction. A continuation
has probability $P/n$ and sends $x$ to $t_i+rx$ forward. In reverse
its probability is $(P/n)(1+x^{\mathsf T}t_i)$, and it sends $x$
to $rx/(1+x^{\mathsf T}t_i)$. The probability of any continuation
is $P$, regardless of $x$, in both directions. The reset
probabilities distinguish all contrasts because the $a_j$ span
$\mathbb R^{n-1}$. By Theorem~\ref{thm:whole-future}, predicting
from $L$ states has loss comparable to the minimum mean squared
error of grouping the contrast vectors into $L$ cells.

After a reset $j$ and $k$ continuations, the forward contrast is
$b+r^ka_j$, where $b$ is the sum of the last $k$ vectors $t_i$
weighted by $1,r,\ldots,r^{k-1}$, most recent first.
In reverse, $b$ is the same sum in chronological order and the
contrast is $r^ka_j/(1+a_j^{\mathsf T}b)$. This follows by
transposing the product of the continuation matrices in the
opposite order. The probabilities of the corresponding past
events are $(1-P)(P/n)^k/n$ forward and this same value multiplied
by $1+a_j^{\mathsf T}b$ backward. The latter factor is uniformly
bounded away from zero and infinity.

Fix a reset $j$. If two words first differ at position $i$ in the
appropriate order, the difference at that position in
$a_j^{\mathsf T}b$ is at least $c r^{i-1}$ for some $c>0$ after
subtracting the entire remaining tail, provided $r$ is small.
The $n^k$ forward points are therefore separated by $\gg r^k$.
Taking the reciprocal of the reverse denominator and multiplying
by $r^ka_j$ changes distances by a factor comparable to $r^k$,
giving separation $\gg r^{2k}$. Choose $k$ with $2L\le n^k<2nL$.
At least half the points are separated from every one of $L$ centres
by a constant times the corresponding scale. Their masses give
lower bounds of orders $(Pr^2)^k$ and $(Pr^4)^k$.

For the forward upper bound, retain the last $k$ continuations, or
the exact word and reset label for shorter ages. For the reverse
bound, store the reset label, age and whole continuation word
through age $k$. At age $s$ with $k<s<2k$ store only its first
$2k-s$ continuations. Store one state for all ages at least $2k$
and use zero contrast there. The state counts in each direction
are $O(n^k)$ by a geometric sum. The worst contrast errors are
$O(r^k)$ and $O(r^{2k})$ respectively and are incurred only at ages
at least $k$, of total probability $P^k$. These rules update from the
retained state and the next symbol, including after a reset.
Taking $n^k$ a suitable fixed fraction of $L$ proves the upper
bounds. Finally $p(xy)$ uses only the first row of the first
matrix and the first column of the second, neither of which depends
on $r$. Cubic order for cyclic direction recovery is necessary here
because all closed-cycle coefficients of degree at most two agree
under reversal as in Theorem~\ref{thm:recover-rates}.

\subsection{Models that agree on short words}\label{app:delayed-contrast}

We prove Theorem~\ref{thm:delayed-contrast} in the same orthonormal
coordinates, now of dimension $d+1$. Let $e_1,\ldots,e_d$ be the
contrast basis and let $S$ be the cyclic permutation
$e_j^{\mathsf T}S=e_{j+1}^{\mathsf T}$ (indices modulo $d$). For
small $t,h,r>0$, with $r<1/4$, set
\[
 A_s=\tfrac14\begin{pmatrix}1&st e_1^{\mathsf T}\\0&rS\end{pmatrix},
 \qquad B_\sigma=\tfrac14\begin{pmatrix}1&0\\\sigma h e_d&0\end{pmatrix},
 \qquad s,\sigma\in\{+1,-1\}.
\]
For instance, take each constant less than $1/(4(d+1))$. In the
original basis each matrix is then close enough to one fourth
of the constant projection to have positive entries. Their sum has contrast
block $rS/2$ and both off-diagonal blocks zero, so the hidden law
is uniform.

A word probability is the mass-to-mass entry of the product.
After leaving the mass coordinate a term needs one $A$ to enter
contrast $1$, another $d-1$ continuations to reach contrast $d$,
and one $B$ to return to mass. Thus $p(w)=4^{-|w|}$ through
length $d$. For a product containing a $B$, rotate to start at
one. Since each $B$ has rank one, its trace is $4^{-|w|}$ times
the product, over runs of continuations, of factors
$1+\sigma h b^{\mathsf T}e_d$, where $b$ is the affine sum for that
run. Each factor is one if the run has fewer than $d$ letters.
For a product of $k$ continuations alone the trace is
$4^{-k}(1+r^k\tr S^k)$. This is $4^{-k}$ for $1\le k<d$, proving
the assertion about short cycles.

Whole-future loss is again comparable to squared contrast error.
For the lower comparison in forward time the probabilities of
$A_+^j B_+$, $0\le j<d$, have contrast coefficients proportional
to $S^j e_d$. In reverse, the probabilities of $A_+^j$ for
$1\le j\le d$, multiplied by $4^j$, have contrasts
$t\sum_{i=0}^{j-1}r^i x^{\mathsf T}(S^{\mathsf T})^i e_1$.
Successive differences give all the coordinates. These probabilities
are marginals of a finite future block, so the lower comparison
follows from Theorem~\ref{thm:whole-future}.
The representation has minimum dimension $d+1$. Indeed the columns
$\mathbf 1,T^{A_+^j B_+}\mathbf 1$ for $0\le j<d$ span that
dimension. So do the rows $\pi T^{A_+^j}$ for $0\le j\le d$:
after removing the factors $4^{-j}$, successive differences
isolate the $d$ rotated contrast vectors. The word probabilities
for these row and column words therefore have a submatrix of rank
$d+1$, a lower bound on the dimension of any representation.

A forward reset gives zero contrast. At age $k$ the contrast is
$b$ with
\[
 b^{\mathsf T}=t\sum_{j=1}^k s_j r^{j-1}e_1^{\mathsf T}S^{j-1},
\]
with signs listed most recent first. The mass of each word at
age $k$, summing over reset signs, is $4^{-k}/2$. The first
differing sign dominates the rest of its coordinate, so the
$2^k$ contrasts are separated by $\gg r^k$. Storing only the
most recent $k$ signs and keeping shorter ages exactly gives
error $O(r^k)$ on a set of probability $2^{-k}$. The separation
and these upper bounds prove the forward exponent.

In reverse, each reset sign $\sigma$ has probability $1/4$
and resets the contrast to $\sigma h e_d$. Write the following
continuation signs in chronological order. The contrast row at age $k$ is
\[
 \frac{\sigma h r^k e_d^{\mathsf T}(S^{\mathsf T})^k}
      {1+\sigma h b^{\mathsf T}e_d}.
\]
The probability of that reset and continuation word at age $k$
is $4^{-k-1}(1+\sigma h b^{\mathsf T}e_d)$ by multiplying the
transposed matrices. The denominator sees only the signs in
positions $d,2d,\ldots$. At $k=dm$ a fixed reset sign thus gives
$2^m$ points with individual masses comparable to $2^{-k-m}$.
The first differing effective sign separates their denominators
by $\gg r^k$, and the points themselves by $\gg r^{2k}$. Choose
$2L\le 2^m<4L$. At least half the points are separated from all
$L$ centres by a fixed multiple of $r^{2k}$. Their masses are
comparable, so they account for a fixed fraction of that age and
reset mass. This gives loss $\gg (r^4/2)^{dm}$.

For the matching upper bound put $K=dm$. Through age $K$ keep
the age, reset sign and all effective signs. At ages
$K<k<2K$ keep only those effective signs in the first $2K-k$
positions. Beyond that range a single state represents zero
contrast. The number of states is $O(2^m)$, by summing
$2^{\lfloor k/d\rfloor}$ up to $K$ and
$2^{\lfloor(2K-k)/d\rfloor}$ for the intermediate ages.
At an intermediate age the error in the denominator from
discarded signs is $O(r^{2K-k})$, hence the error in the contrast
is $O(r^{2K})$. For $k\ge2K$ the contrast itself has this bound.
The error is incurred only on the age tail of mass $2^{-K}$.
Thus the loss is $O((r^4/2)^{dm})$, proving the exponent.
The stored prefixes and ages also update after each symbol.

For $d=2$ the only triples that differ from the product law are
$A_s A_{s'}B_\sigma$. Their probabilities are
$4^{-3}(1+\sigma s htr)$. Keep $h$ and the product $tr$ fixed
while varying $r$ in a small interval. This preserves positivity
and all triple probabilities, and changes both exponents.
For example, take $h=1/29$ and $(r,t)=(1/64,1/96)$ or
$(1/128,1/48)$. At $d=4$ the same two values of $r$ work with
$h=1/29$ and $t=1/96$ fixed, giving equal short cycle traces
as well.

\section{Next-symbol forecasts}\label{app:chain-geometry}\label{sec:processes}

For a stationary process $(X_t)_{t\in\mathbb Z}$ on a finite alphabet
$\mathcal A$, let $\mu^\to$ be the law of the next-symbol forecast
\[
 Y=\Pr(X_0=\cdot\mid X_{-1},X_{-2},\ldots)
\]
on $\Delta_{\mathcal A}$. Write $R_L^\to$ for the infimum of
$\E\KL(Y\Vert\Pr(X_0=\cdot\mid S))$ over past summaries $S$ with
at most $L$ values. Conditioning on the future defines
$\mu^\leftarrow$ and $R_L^\leftarrow$. Distances are Euclidean.

\begin{theorem}\label{thm:processes}
For one-step forecasts the following statements hold.
\begin{enumerate}
\item $R^{\to}_L=\inf_{c_1,\ldots,c_L\in\Delta_{\mathcal A}}
 \int\min_k\KL(y\Vert c_k)\,d\mu^{\to}(y)$.
\item Suppose that for some $A,d>0$ and $\rho_0\ge0$,
$\mu^{\to}(B(y,\rho))\le A\rho^d$ for every $y$ in the support and
$\rho_0\le\rho\le1$. Then $R^{\to}_L\ge\frac1{16}(2AL)^{-2/d}$ for
$1/(2A)\le L\le\rho_0^{-d}/(2A)$.
\item Suppose every coordinate of $Y$ is at least $\delta>0$ almost
surely, and for some $C,D>0$ and $\rho_0\ge0$ the support of
$\mu^{\to}$ is covered by at most $C\rho^{-D}$ balls of radius $\rho$
for $\rho_0\le\rho\le1$. Then $R^{\to}_L\le4\delta^{-1}(C/L)^{2/D}$ for
$C\le L\le C\rho_0^{-D}$.
\end{enumerate}
The same statements hold for forecasts of the next $\ell$ symbols,
with $\mathcal A^\ell$ in place of $\mathcal A$.
\end{theorem}

\begin{proof}
For fixed centres, assigning $Y$ to its cheapest forecast minimizes the
loss. Equation~\eqref{eq:prediction-decomposition} shows that replacing
each centre by its cell mean can only improve the forecast.
This proves part~1.

For part~2, take $\rho=\tfrac12(2AL)^{-1/d}$. Each centre's
$\rho$-ball meeting the support lies in a support-centred
$2\rho$-ball of mass at most $A(2\rho)^d=1/(2L)$. At least half
the mass is therefore farther than $\rho$ from every centre.
Pinsker's inequality gives $R_L^\to\ge\rho^2/4=(2AL)^{-2/d}/16$.

For part~3, use the covering balls at $\rho=(C/L)^{1/D}$.
Their cell means have coordinates at least $\delta$ and lie within
$2\rho$ of every point of the cell. Hence
$\KL(y\Vert c)\le\sum_x(y_x-c_x)^2/c_x\le4\rho^2/\delta$.
For an $\ell$-symbol block use the alphabet $\mathcal A^\ell$.
\end{proof}

A covering bound controls the required number of states; a matching
mass bound gives the same lower exponent. The next example explains
the positive lower bound required for forecast probabilities.

\begin{remark}[Near the boundary]\label{rem:boundary}
The positive lower bound on forecast probabilities in
Theorem~\ref{thm:processes} matters for a uniform upper estimate.
Consider equally weighted Bernoulli forecasts $k/N^2$ for
$0\le k\le N$. Their covering number at scale $\rho$ is
$O(\rho^{-1/2})$ uniformly in $N$, by taking the smaller of
$N+1$ and $O(1+1/(N\rho))$. The curvature of negative
Bernoulli entropy on $(0,1/N]$ is at least $N$. For a cell
of $m$ grid points, the sum of squared distances from the
cell mean is at least $(m-1)/(2N^4)$ by the pairwise variance
identity. Summing over the cells gives a loss of at least
$(N+1-L)/(4(N+1)N^3)$. With $L=\lfloor N/2\rfloor$, this gives
$L^4R_L\gg N$, despite the uniform covering bound with $D=1/2$.
\end{remark}

\renewcommand{\refname}{References for the supporting notes}

\end{document}